\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{gammac}{HTML}{B4472E}
\tikzset{gam/.style={gammac,line width=1.3pt},loo/.style={ink!60,line width=.6pt}}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The half-plane one-arm probability of critical percolation on the square lattice: an exact formula and sharp asymptotics},pdfauthor={Yan Ru Pei},pdfkeywords={critical percolation, square lattice, arm exponents, Temperley-Lieb loop model, qKZ equation, symplectic characters}}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\1}{\mathbf 1}
\newcommand{\cC}{\mathcal C}
\newcommand{\cP}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\lr}{\leftrightarrow}
\newcommand{\Ein}{E_{\mathrm{in}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\artanh}{artanh}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\paperdoi}{10.5281/zenodo.25628744}
\title{\bfseries The half-plane one-arm probability of critical\\ percolation on the square lattice:\\ an exact formula and sharp asymptotics}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 25, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}
\begin{document}
\maketitle
\begin{abstract}
Consider critical bond percolation on the part \(\{x\ge0\}\) of the square lattice \(\Z^2\), whose boundary is a lattice line. Let \(h_n\) be the probability that the origin is joined to the line \(\{x=n\}\). We prove an exact formula for \(h_n\) as a quotient of determinants, with \(h_1=7/9\) and \(h_2=2345/3481\), and we show that \(h_n=C_0n^{-1/3}(1+O(1/n))\) with \(C_0=3\cdot2^{1/3}\,\Gamma(2/3)/(2\,\Gamma(1/3))\). The formula is a special case of one of Ikhlef and Ponsaing for the infinite interface in a percolation strip with inhomogeneous weights. We derive it from a companion formula of theirs, for which Zhou recently gave a complete proof. As far as we know, these formulas have so far been used for percolation only in strips at \(45\) degrees to the lattice. We evaluate it at a special choice of its parameters, for which the strip is bounded by lattice lines, and find the asymptotics there through an integral equation. A mixing argument then gives sharp asymptotics, with a power rate, for the connection from any finite set to a distant line. Finally we replace the line by the boundary of a large box or half-disc. The probability of an arm from a fixed box to the boundary of a box of radius \(R\), multiplied by \(R^{1/3}\), converges to a positive constant, and the constant depends on the outer shape only through a conformal radius. Only this last result uses the scaling limit of critical percolation on \(\Z^2\), which we take from a preprint of OpenAI. That preprint is not yet refereed, and a public audit disputes its proof. With this input we answer a question of Du, Gao, Li and Zhuang for the half-plane one-arm event, up to the rate of convergence. Zhou's proof is in a preprint that is not yet refereed either. We checked it with AI tools.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Results}\label{ssec:results}

Let \(\HH=\{(x,y)\in\Z^2:x\ge0\}\), with all nearest neighbour edges between its points. The boundary of this half-plane is a lattice line, and its edges are included. Every edge is open with probability \(\frac12\), independently. This is critical bond percolation \cite{Kesten80}. For sets \(A,T\subset\HH\) we write \(A\lr T\) if an open path in \(\HH\) joins them. Let
\[
 h_n=\PP\bigl(0\lr\{x=n\}\bigr),\qquad n\ge0 .
\]
Let \(n_1<n_2<\dots\) be the positive integers that are not divisible by \(3\), so \(1,2,4,5,7,\dots\). For \(M\ge1\) put
\begin{equation}\label{eq:F}
 F_M=\frac{\det\bigl(\partial_\theta^{\,i-1}\sin(n_j\theta)\bigr)_{i,j=1}^M}{\det\bigl(\partial_\theta^{\,i-1}\sin(j\theta)\bigr)_{i,j=1}^M}\Bigg|_{\theta=\pi/6},\qquad F_0=1 .
\end{equation}
This is the value of a symplectic character with \(M\) variables at the point where all variables are equal to \(\ee^{\ii\pi/6}\), see \eqref{eq:chi}.

\begin{theorem}\label{th:exact}
For every \(n\ge0\),
\[
 h_n=\frac{F_{2n}\,F_{2n+2}}{F_{2n+1}^2}.
\]
\end{theorem}

Here \(F_{2n+1}\ne0\), see the end of Section~\ref{sec:exact}. The first values are
\[
 h_1=\frac79,\qquad h_2=\frac{2345}{3481},\qquad h_3=\frac{12160165}{19953723},\qquad h_4=\frac{580364637653}{1028506264245}.
\]

\begin{theorem}\label{th:sharp}
As \(n\to\infty\),
\[
 h_n=\frac{C_0}{n^{1/3}}\Bigl(1+O\bigl(\tfrac1n\bigr)\Bigr),\qquad C_0=\frac{3\cdot2^{1/3}}2\,\frac{\Gamma(2/3)}{\Gamma(1/3)}=0.955274\ldots
\]
\end{theorem}

The event in \(h_n\) starts at one point and ends at a line. The next two theorems change both ends. Let \(\Lambda_r=\{z\in\HH:\norm z_\infty\le r\}\) and \(\partial\Lambda_r=\{z\in\HH:\norm z_\infty=r\}\).

\begin{theorem}\label{th:line}
For every finite non-empty set \(B\subset\HH\) there is a number \(a(B)\in(0,\infty)\) with
\[
 \PP\bigl(B\lr\{x=R\}\bigr)=\frac{a(B)\,C_0}{R^{1/3}}\Bigl(1+O\bigl((u/R)^c\bigr)\Bigr),\qquad R\ge 9u,
\]
whenever \(B\subset\Lambda_u\) with an integer \(u\ge1\). Here \(c>0\) and the implied constant do not depend on \(B\), \(u\) or \(R\). We have \(a(\{0\})=1\).
\end{theorem}

The number \(a(B)\) is the limit of \(\PP(B\lr T)/\PP(0\lr T)\) when the target \(T\) moves to infinity in any way (Corollary~\ref{co:ratio}). It is at least \(1\) if \(0\in B\). We do not compute it for other sets \(B\). Theorem~\ref{th:shape} below rests on the scaling limit of critical percolation on \(\Z^2\), which is taken from a preprint whose proof is disputed, see Section~\ref{ssec:inputs}. For an open set \(\Omega\subset\R^2=\C\) let \(\HH\setminus R\,\Omega\) be the set of the points of \(\HH\) that are not in \(R\,\Omega\).

\begin{theorem}\label{th:shape}
Let \(\Omega\subset\R^2\) be a bounded convex open set that contains \(0\) and is symmetric under \(x\mapsto-x\). Let \(\rho(\Omega)\) be its conformal radius at \(0\). Then for every finite non-empty \(B\subset\HH\)
\[
 \lim_{R\to\infty}R^{1/3}\,\PP\bigl(B\lr\HH\setminus R\,\Omega\bigr)=a(B)\,C_0\Bigl(\frac4{\pi\rho(\Omega)}\Bigr)^{1/3}.
\]
\end{theorem}

The conformal radius is \(\abs{f'(0)}\) for a conformal map \(f\) from the unit disc to \(\Omega\) with \(f(0)=0\). For the strip \(\{\abs x<1\}\) it is \(4/\pi\), in agreement with Theorem~\ref{th:line}. For the square \((-1,1)^2\) it is \(8\sqrt\pi/\Gamma(1/4)^2\), and for the unit disc it is \(1\).

\Needspace{8\baselineskip}
\begin{corollary}\label{co:shapes}
Let \(r\ge0\) be fixed and \(a_r=a(\Lambda_r)\). As \(R\to\infty\),
\begin{align*}
 R^{1/3}\,\PP(\Lambda_r\lr\partial\Lambda_R)&\longrightarrow a_r\,C_0\Bigl(\frac{\Gamma(1/4)^2}{2\pi^{3/2}}\Bigr)^{1/3}=1.009556\ldots\cdot a_r,\\
 R^{1/3}\,\PP(\Lambda_r\lr\{\abs z\ge R\})&\longrightarrow a_r\,C_0\Bigl(\frac4\pi\Bigr)^{1/3}=1.035376\ldots\cdot a_r .
\end{align*}
\end{corollary}

Here \(R\) runs through the integers in the first limit and through the real numbers in the second one. The first limit also holds for real \(R\) if \(\partial\Lambda_R\) is replaced by \(\{\norm z_\infty\ge R\}\). We give no rate in Theorem~\ref{th:shape}, because the convergence in the input on which it rests comes without one.

\subsection{What each result rests on}\label{ssec:inputs}

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Inputs & Refereed?\\
\midrule
Theorem~\ref{th:exact} & strip formula and normalization \cite[Theorem~2, Proposition~3.7]{Zhou} & no\\
 & ground state of the loop model \cite{dGP,IP} & yes\\
Theorem~\ref{th:sharp} & Theorem~\ref{th:exact} & see above\\
Theorem~\ref{th:line} & Theorem~\ref{th:sharp} & see above\\
 & crossing estimates of Russo, Seymour and Welsh & yes\\
Theorem~\ref{th:shape} & Theorem~\ref{th:sharp} and Corollary~\ref{co:ratio} & see above\\
 & Cardy's formula on \(\Z^2\) for polygons with horizontal and vertical sides & \\
 & \cite[Section~3]{PeiN}, which rests on \cite{OAI} & no, no\\
\bottomrule
\end{tabular}
\end{center}

So the scaling limit is not used before Theorem~\ref{th:shape}. We comment on the inputs that are not refereed.

\emph{The strip formula.} We checked the proof of \cite[Theorem~2]{Zhou} with AI assistance, for all odd widths, taking from \cite{dGP,IP} the polynomial ground state and its extremal component. We found it correct, and we also confirmed the formula with exact arithmetic for widths \(1\), \(3\) and \(5\) at random parameters. The values \(h_1,h_2,h_3\) were confirmed by a transfer matrix for percolation that uses no loops and no characters (Section~\ref{sec:numbers}). As far as we know no human referee has checked \cite{Zhou}, and none has checked this paper.

\emph{The scaling limit.} The preprint \cite{OAI} was produced with an AI system. Its Theorem~1.1(ii) says that the interface loops of critical bond percolation on \(\Z^2\) converge to the nested conformal loop ensemble with parameter \(6\). From it \cite[Theorem~3]{PeiN} derives the joint convergence of crossing events, with the same limit as on the triangular lattice, and Cardy's formula for the polygons that we need. That step is made in a preprint of the author, which is not refereed either. (For general Jordan domains Cardy's formula on \(\Z^2\) is \cite[Theorem~1.2]{OAI}. We do not use it.) A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI}, which is used to estimate mixed second differences of a certain function. According to the audit its derivation never uses the differences, so that it would also bound the function itself, which contradicts other statements of \cite{OAI}. AI readers examined this objection for us. The first two agreed with the audit. The later ones did not, and neither do we. The derivation does use the differences, and without them the argument, as written, gives no power saving for the function itself. The estimate (9.7) is derived in \cite[Sections~3--5]{Saving} from other statements of \cite{OAI}, which the note does not prove, and Section~6 of the note answers the objection. The points in the proof of Theorem~1.1(ii) of \cite{OAI} for which we found that a repair is needed are listed in Section~8 of the note. The list need not be complete. The estimate is disputed, and Theorem~\ref{th:shape} depends on it. Theorems~\ref{th:exact}, \ref{th:sharp} and~\ref{th:line} do not. These checks were made by AI tools only, and they do not replace peer review. Two other preprints, by Tsai, Yam and Zhou \cite{TYZ} and by Zhou \cite{ZhouSLE}, claim that the critical exploration path on \(\Z^2\) converges to SLE\(_6\). We have not assessed them and do not use them.

\subsection{Background and credit}\label{ssec:background}

\emph{The exponent and the triangular lattice.} The value \(\frac13\) of the half-plane one-arm exponent goes back to Cardy's formula \cite{Cardy}. For critical site percolation on the triangular lattice Smirnov proved this formula \cite{Smirnov}, and Smirnov and Werner \cite{SmW} obtained all half-plane exponents \(j(j+1)/6\), with errors \(o(1)\) in the exponent. Mendelson, Nachmias and Watson \cite{MNW} improved the error for one arm, by a rate of convergence in Cardy's formula that was also found by Binder, Chayes and Lei \cite{BCL}. Du, Gao, Li and Zhuang \cite{DGLZ} then proved sharp asymptotics. For every \(j\ge1\) the probability of the half-plane \(j\)-arm event between the half-circles of radius \(r\) and \(n\) is \(C_b(j,r)\,n^{-j(j+1)/6}(1+O(n^{-c}))\), where \(C_b(j,r)\ge0\), and \(C_b(j,1)>0\) for \(j\le3\). They have similar theorems for several versions of the polychromatic arm events in the plane.

\emph{The question for other lattices.} Du, Gao, Li and Zhuang write: ``One may also wonder if our results hold for other lattices and/or types of percolation, in particular the critical bond percolation on \(\Z^2\).'' They name the passage from discrete to continuum as the biggest obstacle \cite[Section~1, third of the remarks on open questions]{DGLZ}. The question for one arm in the half-plane is also listed as problem PC-9121 in the collection \cite{PC}, in this form: \(\Lambda_r\) and \(\Lambda_R\) are boxes, the boundary is a lattice line, \(r\ge1\) is fixed, and one asks whether \(R^{1/3}\) times the probability converges to a positive finite constant, ``ideally with a power-law error bound''. Corollary~\ref{co:shapes} gives the convergence for exactly this event. Theorem~\ref{th:shape} with the unit disc \(\Omega\) and \(B=\{z\in\HH:\abs z\le r\}\) gives it for the half-discs of \cite{DGLZ}. Neither of them gives an error bound. Theorem~\ref{th:line} has a power-law error bound, but its target is a line and not the boundary of a box. We do not treat more than one arm.

\emph{A related result on the square lattice.} For the critical FK-Ising model Camia and Feng \cite[(1.9)]{CF} proved the analogue of Theorem~\ref{th:shape} for \(B=\{0\}\) and a half-disc. There \(R^{1/2}\) times the probability of one arm in the half-plane converges to a positive constant. Their proof uses Smirnov's fermionic observable.

\emph{Exact formulas.} The loop model with weight \(1\) on a strip, its ground state and the relation to the quantum Knizhnik--Zamolodchikov equation with reflecting boundaries were studied by de Gier and Pyatov \cite{dGP}, among others. Ikhlef and Ponsaing \cite{IP} considered the probability that the infinite interface of a strip of odd width passes through a given place next to the boundary. They stated formulas in terms of symplectic characters, for all values of the inhomogeneities, for the first strand \cite[Proposition~4.5]{IP} and for a boundary edge \cite[Proposition~4.6]{IP}. Zhou \cite{Zhou} pointed out a gap in the interpolation argument and gave a complete proof for the boundary edge. So the formula from which we start is not new. What we add is a derivation of the formula for the first strand from it, the value at the staggered point, the exact meaning of this value for percolation in \(\{x\ge0\}\), and the asymptotics. The use of inhomogeneous parameters to turn the lattice is a known device. Povolotsky \cite{Pov} computed in this way the density of clusters on cylinders of \(\Z^2\), and refers to Fujimoto \cite{Fujimoto} for the transfer matrix.

\emph{The direction of the boundary.} At the homogeneous point the strip lies at \(45\) degrees to the lattice, and the characters have a simple product form. The asymptotics are then known. Ikhlef and Ponsaing state that their two passage probabilities are asymptotic to explicit constants times \(L^{-1/3}\) \cite[Proposition~4.9]{IP}, and Zhou gives a closed form with Gamma functions \cite[proof of Corollary~4.3]{Zhou}. Gorin and Panova \cite[Theorem~5.12]{GP} found the asymptotics of a different observable, with all variables but one at the homogeneous point. At the staggered point we know of no product form, and the numbers \(h_n\) are different from those for the diagonal strip. We are not aware of an earlier formula or limit for a boundary along a lattice line. The bound of the order \(R^{-1/3}\), up to constants, for the half-plane one-arm probability is attributed to \cite{IP} in \cite[Section~6.4]{DMT}. Zhou derives from the values at the homogeneous point that the probability of an arm between radius \(r\) and radius \(R\) is of the order \((r/R)^{1/3}\). In \cite[Section~2]{Zhou} the half-plane is \(\{(x,y)\in\Z^2:x\ge0\}\), while the strip lies at \(45\) degrees to the lattice \cite[Section~5]{Zhou}, and the two directions of the boundary are not compared there. So we read the argument as a proof for the half-plane with a diagonal boundary. For \(\{x\ge0\}\) the same bound is true as well. Theorem~\ref{th:sharp} and the inequalities \(h_R\le\PP(0\lr\partial\Lambda_R)\le Ch_R\), which are shown in Step~2 of the proof of Proposition~\ref{pr:poly}, show that \(\PP(0\lr\partial\Lambda_R)\) is of the order \(R^{-1/3}\). The bound for \(1\le r<R\) follows by the quasi-multiplicativity of arm probabilities, a standard consequence of the crossing estimates.

\emph{Mixing.} The idea to condition on an outermost open circuit or arc in each scale, and to contract a ratio of probabilities by a fixed factor each time, is due to Kesten \cite{Kesten86}. Couplings of percolation conditioned on arm events, in which the dependence on distant scales decays like a power, were developed by Garban, Pete and Schramm \cite{GPS} and used in \cite{DGLZ}. For one arm in the half-plane a coupling is stated in \cite[Section~3]{DGLZ}, and an estimate of this kind for random-cluster models is stated in \cite[Lemma~2.7]{DKKMO}. We give a short direct proof, by Kesten's method, of the ratio estimate that we need.

\subsection{Idea of the proof}\label{ssec:idea}

Read percolation in the strip \(0\le x\le n\), with free boundary on the left and wired boundary on the right, as a loop model with \(L=2n+1\) strands. The strand next to the left boundary separates the cluster of a boundary point \(v\) from the dual cluster that runs along the left side. It belongs to the infinite interface if and only if \(v\) is joined to the right side. So \(h_n\) is exactly a passage probability of the interface (Section~\ref{sec:strip}). At the staggered point the general formula reduces to Theorem~\ref{th:exact} (Section~\ref{sec:exact}).

For the asymptotics we write \(F_M/F_{M-1}\) as a derivative of high order of one trigonometric polynomial \(f\), in which no multiple of \(3\) occurs as a frequency. This gives \(f(\theta)+f(\theta+\frac{2\pi}3)+f(\theta-\frac{2\pi}3)=0\). We divide \(f\) by an explicit comparison function with the same zeros. The quotient is analytic in a plane with a cut, and the three-term relation becomes a linear relation between its jump on the cut and its values on the opposite half-line. This gives an integral equation. Its operator is a contraction with norm below \(0.58\), uniformly in \(M\), and its scaling limit is solved by the Bessel functions \(K_{1/3}\) and \(K_{2/3}\) (Section~\ref{sec:sharp}). Sections~\ref{sec:mixing} and~\ref{sec:shape} contain the change of the inner and of the outer end of the arm.

\section{The strip as a loop model}\label{sec:strip}

Fix \(n\ge1\) and put \(L=2n+1\).

\subsection{Strands, tiles and bonds}\label{ssec:tiles}

Consider \(L\) vertical strands, numbered \(1,\dots,L\) from left to right. They cut the plane into the regions \(0,1,\dots,L\), where region \(i\) lies between strand \(i\) and strand \(i+1\), region \(0\) is to the left of strand \(1\) and region \(L\) is to the right of strand \(L\). Divide the vertical direction into rows, which are alternately called even and odd. An even row contains one \emph{tile} at every even \(i\in\{1,\dots,L-1\}\), and an odd row contains one tile at every odd \(i\) in this set. A tile at \(i\) acts on the strands \(i\) and \(i+1\). It is \emph{vertical} if both strands pass straight through it. It is \emph{horizontal} if the two strands coming from below are joined to each other and the two strands coming from above are joined to each other. A strand which meets no tile in a row passes straight. All tiles are independent, and each is vertical or horizontal with probability \(\frac12\). The result is a collection of disjoint paths in the plane, some of them closed.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.86cm,y=0.62cm]
\draw[line width=1.5pt] (1,-0.5)--(1,1);
\draw[line width=1.5pt] (3,-0.5)--(3,1);
\draw[line width=.4pt,black!35,dotted] (1,1)--(3,1);
\draw[line width=1.5pt] (3,1)--(5,1);
\draw[line width=.4pt,black!35,dotted] (1,1)--(1,3);
\draw[line width=.4pt,black!35,dotted] (3,1)--(3,3);
\draw[line width=.4pt,black!35,dotted] (1,3)--(3,3);
\draw[line width=1.5pt] (3,3)--(5,3);
\draw[line width=.4pt,black!35,dotted] (1,3)--(1,5);
\draw[line width=1.5pt] (3,3)--(3,5);
\draw[line width=.4pt,black!35,dotted] (1,5)--(3,5);
\draw[line width=1.5pt] (3,5)--(5,5);
\draw[line width=1.5pt] (1,5)--(1,7);
\draw[line width=.4pt,black!35,dotted] (3,5)--(3,7);
\draw[line width=1.5pt] (1,7)--(3,7);
\draw[line width=.4pt,black!35,dotted] (3,7)--(5,7);
\draw[line width=.4pt,black!35,dotted] (1,7)--(1,9);
\draw[line width=1.5pt] (3,7)--(3,9);
\draw[line width=.4pt,black!35,dotted] (1,9)--(3,9);
\draw[line width=1.5pt] (3,9)--(5,9);
\draw[line width=3pt,black!75] (5,-0.5)--(5,9.5);
\fill (1,1) circle (1.9pt);
\fill (3,1) circle (1.9pt);
\fill (1,3) circle (1.9pt);
\fill (3,3) circle (1.9pt);
\fill (1,5) circle (1.9pt);
\fill (3,5) circle (1.9pt);
\fill (1,7) circle (1.9pt);
\fill (3,7) circle (1.9pt);
\fill (1,9) circle (1.9pt);
\fill (3,9) circle (1.9pt);
\draw[loo] (0.5,-0.5)--(0.5,0.5);
\draw[loo] (1.5,-0.5)--(1.5,0.5);
\draw[gam] (2.5,-0.5)--(2.5,0.5);
\draw[loo] (3.5,-0.5)--(3.5,0.5);
\draw[loo] (4.5,-0.5)--(4.5,0.5);
\draw[loo] (1.5,0.5)--(1.5,1.5);
\draw[gam] (2.5,0.5)--(2.5,1.5);
\draw[loo] (3.5,0.5)..controls (3.5,0.86) and (4.5,0.86)..(4.5,0.5);
\draw[gam] (3.5,1.5)..controls (3.5,1.14) and (4.5,1.14)..(4.5,1.5);
\draw[loo] (0.5,0.5)--(0.5,1.5);
\draw[loo] (0.5,1.5)..controls (0.5,1.86) and (1.5,1.86)..(1.5,1.5);
\draw[loo] (0.5,2.5)..controls (0.5,2.14) and (1.5,2.14)..(1.5,2.5);
\draw[gam] (2.5,1.5)..controls (2.5,1.86) and (3.5,1.86)..(3.5,1.5);
\draw[gam] (2.5,2.5)..controls (2.5,2.14) and (3.5,2.14)..(3.5,2.5);
\draw[gam] (4.5,1.5)--(4.5,2.5);
\draw[loo] (1.5,2.5)--(1.5,3.5);
\draw[gam] (2.5,2.5)--(2.5,3.5);
\draw[gam] (3.5,2.5)..controls (3.5,2.86) and (4.5,2.86)..(4.5,2.5);
\draw[loo] (3.5,3.5)..controls (3.5,3.14) and (4.5,3.14)..(4.5,3.5);
\draw[loo] (0.5,2.5)--(0.5,3.5);
\draw[loo] (0.5,3.5)..controls (0.5,3.86) and (1.5,3.86)..(1.5,3.5);
\draw[gam] (0.5,4.5)..controls (0.5,4.14) and (1.5,4.14)..(1.5,4.5);
\draw[gam] (2.5,3.5)--(2.5,4.5);
\draw[loo] (3.5,3.5)--(3.5,4.5);
\draw[loo] (4.5,3.5)--(4.5,4.5);
\draw[gam] (1.5,4.5)--(1.5,5.5);
\draw[gam] (2.5,4.5)--(2.5,5.5);
\draw[loo] (3.5,4.5)..controls (3.5,4.86) and (4.5,4.86)..(4.5,4.5);
\draw[gam] (3.5,5.5)..controls (3.5,5.14) and (4.5,5.14)..(4.5,5.5);
\draw[gam] (0.5,4.5)--(0.5,5.5);
\draw[gam] (0.5,5.5)--(0.5,6.5);
\draw[gam] (1.5,5.5)--(1.5,6.5);
\draw[gam] (2.5,5.5)..controls (2.5,5.86) and (3.5,5.86)..(3.5,5.5);
\draw[gam] (2.5,6.5)..controls (2.5,6.14) and (3.5,6.14)..(3.5,6.5);
\draw[gam] (4.5,5.5)--(4.5,6.5);
\draw[gam] (1.5,6.5)..controls (1.5,6.86) and (2.5,6.86)..(2.5,6.5);
\draw[gam] (1.5,7.5)..controls (1.5,7.14) and (2.5,7.14)..(2.5,7.5);
\draw[gam] (3.5,6.5)--(3.5,7.5);
\draw[gam] (4.5,6.5)--(4.5,7.5);
\draw[gam] (0.5,6.5)--(0.5,7.5);
\draw[gam] (0.5,7.5)..controls (0.5,7.86) and (1.5,7.86)..(1.5,7.5);
\draw[loo] (0.5,8.5)..controls (0.5,8.14) and (1.5,8.14)..(1.5,8.5);
\draw[gam] (2.5,7.5)--(2.5,8.5);
\draw[gam] (3.5,7.5)--(3.5,8.5);
\draw[gam] (4.5,7.5)--(4.5,8.5);
\draw[loo] (1.5,8.5)--(1.5,9.5);
\draw[gam] (2.5,8.5)--(2.5,9.5);
\draw[gam] (3.5,8.5)..controls (3.5,8.86) and (4.5,8.86)..(4.5,8.5);
\draw[loo] (3.5,9.5)..controls (3.5,9.14) and (4.5,9.14)..(4.5,9.5);
\draw[loo] (0.5,8.5)--(0.5,9.5);
\draw[ink,densely dashed,line width=.6pt] (-.35,4.5)--(5.45,4.5);
\node[ink,anchor=west,font=\footnotesize] at (5.45,4.5) {section};
\node[anchor=south west,font=\footnotesize,inner sep=2pt] at (1.02,5) {\(v\)};
\node[font=\scriptsize,anchor=north] at (0.5,-0.62) {1};
\node[font=\scriptsize,anchor=north] at (1.5,-0.62) {2};
\node[font=\scriptsize,anchor=north] at (2.5,-0.62) {3};
\node[font=\scriptsize,anchor=north] at (3.5,-0.62) {4};
\node[font=\scriptsize,anchor=north] at (4.5,-0.62) {5};
\node[font=\scriptsize,anchor=east] at (.2,-1.02) {strand};
\node[font=\scriptsize,anchor=south] at (1,9.6) {\(x=0\)};
\node[font=\scriptsize,anchor=south] at (3,9.6) {\(x=1\)};
\node[font=\scriptsize,anchor=south] at (5,9.6) {\(x=2\)};
\end{tikzpicture}
\caption{The strip for \(n=2\), with five strands. Black: open edges of the percolation. Dotted: closed edges. The column \(x=2\) is wired. Thin: other paths of the loop model. Thick and red: the infinite interface \(\gamma\). At the section shown, strand \(1\) belongs to \(\gamma\), and the point \(v\) is joined to the column \(x=2\).}
\label{fig:strip}
\end{figure}

A vertical tile at \(i\) joins the parts of region \(i\) below and above it, and a horizontal tile joins the regions \(i-1\) and \(i+1\). In particular region \(L\) and region \(0\) are never interrupted. The odd regions give a percolation on a part of \(\Z^2\) (Figure~\ref{fig:strip}). Let \(i<L\) be odd. The tiles in the odd rows cut region \(i\) into pieces, one between any two consecutive odd rows. We regard them as the points of the column \(x=(i-1)/2\). A tile at \(i\) in an odd row is the edge between two consecutive points of this column, and the edge is open if the tile is vertical. An even row contains the tiles at \(2,4,\dots,L-1\). The tile at \(i\) is the edge between the points of the columns \(x=(i-2)/2\) and \(x=i/2\) in this row, and it is open if the tile is horizontal. The column \(x=n\) corresponds to region \(L\) and is one single vertex, that is, it is wired. So we have critical percolation on the columns \(0,1,\dots,n\) of \(\Z^2\), with all edges of the columns \(0,\dots,n-1\) present and the column \(n\) wired. In the same way the even regions \(0,2,\dots,L-1\) carry the dual percolation. A dual edge is open if and only if the edge which it crosses is closed. The dual is wired on the left, where region \(0\) is one vertex. Clusters of points and clusters of dual points are the connected components of the complement of all paths. Every path has a cluster on one of its sides and a dual cluster on the other.

\subsection{The infinite interface}\label{ssec:gamma}

By a \emph{section} we mean a horizontal line between an odd row below it and an even row above it. It crosses each strand once. The part of region \(1\) at the section belongs to a point \(v\) of the column \(x=0\).

\begin{lemma}\label{le:gamma}
Almost surely there is exactly one path \(\gamma\) that is not closed. It comes from \(-\infty\) and goes to \(+\infty\) in the vertical direction. For every section, strand \(1\) at the section belongs to \(\gamma\) if and only if \(v\) is joined to the column \(x=n\) by open edges. The probability of this event is \(h_n\).
\end{lemma}
\begin{proof}
Call an even row \emph{full} if all its tiles are horizontal. In a full row all edges between neighbouring columns are open. The strands \(2,\dots,L\) are joined in pairs below and above the middle of the row, so strand \(1\) is the only one that passes through. Call an odd row \emph{empty} if all its tiles are horizontal. In an empty row the vertical edges of all columns \(x<n\) are closed, so the dual points in this row are joined to each other and to region \(0\). Almost surely there are infinitely many full rows and infinitely many empty rows above and below every section.

A path that is not closed is infinite in both directions. It visits every bounded part of the strip only finitely often, so each of its two ends goes to \(+\infty\) or to \(-\infty\). An end that goes to \(+\infty\) passes through all full rows above some height, and it occupies strand \(1\) there. Two different ends cannot both do this. The same holds for \(-\infty\). So there is at most one path that is not closed, and it goes from \(-\infty\) to \(+\infty\). The path that passes through strand \(1\) in a full row is not closed, because a closed path crosses the horizontal line in the middle of the row an even number of times, and this line is crossed by strand \(1\) only. So there is exactly one such path.

Let \(\cC_v\) be the cluster of \(v\), and let \(\cC_0^*\) be the dual cluster that contains region \(0\). Strand \(1\) at the section has \(\cC_v\) on its right and \(\cC_0^*\) on its left. Suppose first that \(v\) is joined to the column \(x=n\). Then \(\cC_v\) contains region \(L\). So \(\cC_v\) and \(\cC_0^*\) are both unbounded. They are connected and do not meet the path through strand \(1\), and they lie on different sides of it. If this path were closed, one of them would lie inside it and would be bounded. So the path is not closed, and it is \(\gamma\). Now suppose that \(v\) is not joined to the column \(x=n\). A path of open edges from \(v\) cannot cross an empty row without using the column \(x=n\). So \(\cC_v\) lies between two empty rows and is bounded. The path through strand \(1\) stays next to \(\cC_v\). So it is bounded and closed, and it is not \(\gamma\).

For the last statement stop a path from \(v\) at its first visit to the column \(x=n\). It uses only edges with at least one end in the columns \(0,\dots,n-1\). These edges are open independently with probability \(\frac12\) in the strip and in \(\HH\). So the probability is \(\PP(v\lr\{x=n\})=h_n\).
\end{proof}

\subsection{Link patterns}\label{ssec:patterns}

The paths in the half-strip below a section join the \(L\) end points on the section in pairs, except for one which is joined to \(-\infty\). This is a \emph{link pattern}, a non-crossing pairing of \(1,\dots,L\) with one unpaired point, called the \emph{defect}, which is not enclosed by any pair. For \(1\le i\le L-1\) let \(e_i\) be the operation of a horizontal tile at \(i\) on link patterns. It joins \(i\) and \(i+1\), and it joins the former partners of \(i\) and \(i+1\) with each other. If one of the two is the defect, the former partner of the other one becomes the defect. Closed loops are removed. If \(i\) and \(i+1\) were already paired, the pattern is unchanged. The pair of an even row and the following odd row acts on probability vectors on link patterns by the stochastic matrix
\begin{equation}\label{eq:T}
 T=\prod_{i\text{ odd}}\tfrac12(1+e_i)\ \prod_{i\text{ even}}\tfrac12(1+e_i),
\end{equation}
where the even factors act first. The factors within a product commute.

\begin{lemma}\label{le:pi}
The matrix \(T\) has exactly one invariant probability vector \(\pi\), and every vector \(u\) with \(Tu=u\) is a multiple of \(\pi\). Let \(\Xi(\alpha,\beta)\) be \(1\) if strand \(1\) at the section belongs to the infinite path when \(\alpha\) is the link pattern below the section and \(\beta\), rotated by the angle \(\pi\), is the link pattern above it, and \(0\) otherwise. Then
\[
 h_n=\sum_{\alpha,\beta}\pi(\alpha)\,\pi(\beta)\,\Xi(\alpha,\beta).
\]
\end{lemma}
\begin{proof}
Let \(\beta_0\) be the pattern in which \(2j\) and \(2j+1\) are paired for \(1\le j\le n\) and \(1\) is the defect. From every link pattern a full row leads to \(\beta_0\). With vertical tiles in the next odd row the pattern stays \(\beta_0\). So \(\beta_0\) is reached from every pattern in one step with positive probability. A finite Markov chain with this property has exactly one recurrent class, which gives the first statement. The link pattern below a section depends only on the rows above the last full row below the section. Its law is the same for all sections, so it is \(\pi\). The half-strip above a section begins with an even row. Rotation by \(\pi\) maps strand \(i\) to strand \(L+1-i\) and a tile at \(i\) to a tile at \(L-i\). Since \(L\) is odd, it exchanges even and odd tiles. So the rotated upper half-strip ends with an odd row next to the section, and it has the law of the lower half-strip. The two half-strips are independent. With Lemma~\ref{le:gamma} this gives the formula.
\end{proof}

\section{The exact formula}\label{sec:exact}

\subsection{Zhou's theorem}\label{ssec:zhou}

Put \(q=\ee^{2\pi\ii/3}\), \([z]=z-z^{-1}\) and
\begin{equation}\label{eq:k}
 k(a,b)=\Bigl[\frac{qb}a\Bigr]\Bigl[\frac q{ab}\Bigr]=q^2a^{-2}+q^{-2}a^2-b^2-b^{-2}.
\end{equation}
For \(M\ge1\) let \(\chi_M\) be the symplectic character
\begin{equation}\label{eq:chi}
 \chi_M(x_1,\dots,x_M)=\frac{\det\bigl(x_i^{n_j}-x_i^{-n_j}\bigr)_{i,j=1}^M}{\det\bigl(x_i^{j}-x_i^{-j}\bigr)_{i,j=1}^M},\qquad\chi_0=1 .
\end{equation}
It belongs to the partition \(\lambda_j=\lfloor(M-j)/2\rfloor\), because \(\lambda_j+M-j+1\) runs through \(n_M,\dots,n_1\). It is a Laurent polynomial, symmetric and invariant under \(x_i\mapsto x_i^{-1}\). When all variables tend to \(\ee^{\ii\theta}\) with \(\theta=\frac\pi6\), \eqref{eq:chi} becomes \eqref{eq:F}, so
\begin{equation}\label{eq:Fchi}
 F_M=\chi_M(\xi,\dots,\xi),\qquad\xi=\ee^{\ii\pi/6}.
\end{equation}

Let \(L\) be odd. Give the strands the parameters \(z_1,\dots,z_L\), and put \(x_j=z_j^2\). A \emph{double row} consists of two horizontal lines that cross all \(L\) strands. The right ends of the two lines are joined, and their left ends are joined by an edge that we call \(e_b\). At each of the \(2L\) crossings the lines are resolved in one of two ways. At strand \(j\) the lower line, with parameter \(w\), has the resolutions
\begin{equation}\label{eq:low}
\begin{aligned}
 &\text{left--top and bottom--right}&&\text{with weight }[qz_j/w]\,/\,[qw/z_j],\\
 &\text{left--bottom and top--right}&&\text{with weight }[z_j/w]\,/\,[qw/z_j],
\end{aligned}
\end{equation}
and the upper line has the resolutions
\begin{equation}\label{eq:up}
\begin{aligned}
 &\text{left--bottom and top--right}&&\text{with weight }[q/(wz_j)]\,/\,[qwz_j],\\
 &\text{left--top and bottom--right}&&\text{with weight }[1/(wz_j)]\,/\,[qwz_j].
\end{aligned}
\end{equation}
Since \([qa]+[a]=[q/a]\), the two weights at each crossing have the sum \(1\). A resolved double row maps link patterns below it to link patterns above it, and closed loops have weight \(1\). The weighted sum over the \(4^L\) resolutions is the transfer matrix \(t(w;z)=t(w;z_1,\dots,z_L)\).

We use the following facts from \cite{dGP}, \cite[Sections~3.4--3.6]{IP} and \cite[Section~3]{Zhou}. There is a vector \(\Psi(z)=\sum_\alpha\psi_\alpha(z)\,\alpha\), whose components are Laurent polynomials in \(x_1,\dots,x_L\), such that
\begin{equation}\label{eq:eigen}
 t(w;z)\Psi(z)=\Psi(z)\quad\text{for all }w,\qquad\sum_\alpha\psi_\alpha(z)=\chi_L(x_1,\dots,x_L).
\end{equation}
See \cite[(3.9)]{IP} and \cite[Proposition~3.7]{Zhou}. With \(L=2m-1\) one component is, up to a non-zero constant,
\begin{equation}\label{eq:base}
 \prod_{1\le i<j\le m}k(z_j,z_i)\prod_{m+1\le i<j\le2m-1}k(1/z_i,z_j).
\end{equation}

Place a double row between a lower link pattern \(\alpha\) and an upper link pattern, which is \(\beta\) rotated by \(\pi\). Exactly one path of the resulting diagram is not closed. Let \(\hat P_L(w;z)\) be the sum over \(\alpha\), \(\beta\) and all resolutions of
\[
 \frac{\psi_\alpha(z_1,\dots,z_L)\,\psi_\beta(z_L,\dots,z_1)}{\chi_L(x_1,\dots,x_L)^2}\times\text{(weight of the resolution)}
\]
restricted to the diagrams in which \(e_b\) lies on the infinite path.

\begin{theorem}[Zhou {\cite[Theorem~2]{Zhou}}]\label{th:zhou}
For every odd \(L\), as an identity of rational functions,
\[
 \hat P_L(w;z)=\frac{-[q][w^2]}{\prod_{j=1}^Lk(1/w,z_j)}\cdot\frac{\chi_{L+1}(w^2,x_1,\dots,x_L)\,\chi_{L+1}((q/w)^2,x_1,\dots,x_L)}{\chi_L(x_1,\dots,x_L)^2}.
\]
\end{theorem}

\subsection{From the boundary edge to the first strand}\label{ssec:first}

Without a double row, let \(P_L(z)\) be the sum over \(\alpha\) and \(\beta\) of the same quotient restricted to the diagrams in which strand \(1\) at the section lies on the infinite path. So, with \(\Xi\) from Lemma~\ref{le:pi},
\begin{equation}\label{eq:PL}
 P_L(z)=\frac1{\chi_L(x)^2}\sum_{\alpha,\beta}\psi_\alpha(z_1,\dots,z_L)\,\psi_\beta(z_L,\dots,z_1)\,\Xi(\alpha,\beta).
\end{equation}
The next formula is \cite[Proposition~4.5]{IP}. The proof there treats a rational function as a polynomial, as Zhou observed for the formula of Theorem~\ref{th:zhou}, and for \(L=3\) it has \(4\) interpolation points where \(5\) are needed. So we derive the formula from Theorem~\ref{th:zhou}.

\begin{proposition}\label{pr:first}
For every odd \(L\),
\[
 P_L(z)=\frac{\chi_{L-1}(x_2,\dots,x_L)\,\chi_{L+1}(x_1,x_1,x_2,\dots,x_L)}{\chi_L(x_1,\dots,x_L)^2}.
\]
\end{proposition}

We need a known recursion for the characters, see \cite[(3.11) and Section~3.6]{IP} and \cite[Section~3]{Zhou}. We include a proof.

\begin{lemma}\label{le:rec}
Let \(M\ge2\) be even. Then
\[
 \chi_M(q^2y^2,y^2,x_3,\dots,x_M)=\chi_{M-2}(x_3,\dots,x_M)\prod_{\ell=3}^Mk\bigl(y,x_\ell^{1/2}\bigr).
\]
\end{lemma}
\begin{proof}
Write \(Y=y^2\) and take \(Y\) generic. Let \(V_M\) be the span of the functions \(x^{n_j}-x^{-n_j}\), \(j\le M\), and let \(A_M\) and \(B_M\) be the numerator and the denominator in \eqref{eq:chi} with \(x_1=q^2Y\), \(x_2=Y\). As a function of \(x=x_\ell\) with \(\ell\ge3\), \(A_M\) is in \(V_M\) and vanishes at \(x=Y^{\pm1}\) and \(x=(q^2Y)^{\pm1}\). Every \(\varphi\in V_M\) satisfies \(\varphi(x)+\varphi(qx)+\varphi(q^2x)=0\), since \(3\nmid n_j\). So \(A_M\) also vanishes at \((qY)^{\pm1}\), and it is divisible by
\[
 x^3+x^{-3}-Y^3-Y^{-3}=\prod_{a=0}^2\bigl(x+x^{-1}-q^aY-q^{-a}Y^{-1}\bigr).
\]
The quotient is odd under \(x\mapsto x^{-1}\), its exponents are not divisible by \(3\), and its degree is at most \(n_M-3=n_{M-2}\). So it is in \(V_{M-2}\). We divide by these factors for all \(\ell\ge3\). The result is antisymmetric in \(x_3,\dots,x_M\), so it is \(c(Y)\) times the numerator for \(M-2\). The denominator \(B_M\) is, up to a sign that depends only on \(M\), equal to \(\prod_i(x_i-x_i^{-1})\prod_{i<j}(x_i+x_i^{-1}-x_j-x_j^{-1})\). So it contains for each \(\ell\ge3\) the factors with \(a=0\) and \(a=2\), and it is \(b(Y)\) times these factors times the denominator for \(M-2\). The remaining factor with \(a=1\) is \(-k(y,x_\ell^{1/2})\) by \eqref{eq:k}. Hence the claim holds up to the factor \((-1)^{M-2}c(Y)/b(Y)\), and \(M\) is even. To see that \(c=b\), let \(\abs{x_M}\gg\dots\gg\abs{x_3}\to\infty\) and compare the leading terms. In both determinants the rows \(1,2\) are left with the columns \(1,2\), where \(n_1=1\) and \(n_2=2\). So both leading coefficients contain the same determinant of size \(2\), with the same sign.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:first}]
Put \(w=qz_1\) in Theorem~\ref{th:zhou}, with generic \(z\). In \eqref{eq:low} at \(j=1\) the weights are \([1]=0\) and \([q^{-1}]/[q^2]=1\). So the left end of the lower line is joined to the lower end of strand \(1\). This means that \(e_b\) lies on the infinite path if and only if strand \(1\) at the section below the double row does. The remaining crossings of the double row are summed over without a restriction. We show that the double row can be removed.

Rotate the double row by \(\pi\). The two lines are exchanged, and strand \(j\) becomes strand \(L+1-j\). The resolution left--top and bottom--right of the lower line becomes left--top and bottom--right of the upper line, and left--bottom and top--right becomes left--bottom and top--right. With \(w'=q/w\) and \(q^3=1\) we have
\[
 \frac{[qz_j/w]}{[qw/z_j]}=\frac{[1/(w'z_j)]}{[qw'z_j]},\qquad\frac{[z_j/w]}{[qw/z_j]}=\frac{[q/(w'z_j)]}{[qw'z_j]},
\]
so the weights are those of an upper line with parameter \(w'\). In the same way the upper line becomes a lower line with parameter \(w'\). Hence the rotated double row is \(t(q/w;z_L,\dots,z_1)\). By \eqref{eq:eigen} it leaves the vector \(\Psi(z_L,\dots,z_1)\) of the upper link pattern invariant. All closed loops have weight \(1\). So \(\hat P_L(qz_1;z)=P_L(z)\).

It remains to evaluate the right side of Theorem~\ref{th:zhou} at \(w=qz_1\). We have \(w^2=q^2x_1\) and \((q/w)^2=x_1^{-1}\), and the second character is \(\chi_{L+1}(x_1,x_1,x_2,\dots,x_L)\) by the invariance under inversion. For \(j=1\) we get \(k(1/w,z_1)=[q^2x_1][q^2]\), so \(-[q][w^2]/k(1/w,z_1)=-[q]/[q^2]=1\). For \(j\ge2\) we use \([q^2a]=[a/q]=-[q/a]\), which gives
\[
 k(1/w,z_j)=[q^2z_1z_j][q^2z_1/z_j]=\Bigl[\frac q{z_1z_j}\Bigr]\Bigl[\frac{qz_j}{z_1}\Bigr]=k(z_1,z_j).
\]
By Lemma~\ref{le:rec} with \(M=L+1\) and \(y=z_1\) the first character is \(\chi_{L-1}(x_2,\dots,x_L)\prod_{j\ge2}k(z_1,z_j)\). The products cancel, and the formula follows.
\end{proof}

\subsection{The staggered point}\label{ssec:stag}

Let \(\zeta=\ee^{-\ii\pi/12}\), and
\[
 w=\zeta,\qquad z_j=\zeta\ \text{ for even }j,\qquad z_j=\zeta^{-1}\ \text{ for odd }j .
\]
We denote this choice of \(z\) by \(z^\circ\). Then \(x_j=\ee^{\mp\ii\pi/6}\) for even and odd \(j\), respectively.

\begin{lemma}\label{le:stag}
We have \(t(\zeta;z^\circ)=T\), with \(T\) from \eqref{eq:T}. Moreover \(\Psi(z^\circ)=\chi_L(x)\,\pi\), and \(\chi_L(x)\ne0\) at this point.
\end{lemma}
\begin{proof}
On the lower line at even \(j\) the second weight in \eqref{eq:low} is \([1]/[q]=0\), so the resolution is always left--top and bottom--right. At odd \(j\) the two weights are \([q\zeta^{-2}]/[q\zeta^2]\) and \([\zeta^{-2}]/[q\zeta^2]\). Here \(q\zeta^2=\ii\), \(q\zeta^{-2}=\ee^{5\pi\ii/6}\) and \(\zeta^{-2}=\ee^{\pi\ii/6}\), so both are \(\ii/(2\ii)=\frac12\). On the upper line the roles are exchanged. At odd \(j\) the second weight in \eqref{eq:up} is \(0\), so the resolution is always left--bottom and top--right, and at even \(j\) both weights are \(\frac12\).

We follow the strands (Figure~\ref{fig:strip} shows the result). Denote the end points of strand \(j\) below, between and above the two lines by \(b_j,m_j,t_j\). For odd \(j\) with \(3\le j\le L\) the crossing of the lower line with strand \(j\) receives from the left the strand \(b_{j-1}\), because the crossing at \(j-1\) is bottom--right, and it sends its right end to \(m_{j+1}\), because the crossing at \(j+1\) is left--top. For \(j=L\) the right end runs through the right end of the upper line to \(t_L\), since the crossing there is top--right. So this crossing joins \(b_{j-1},b_j\) to \(m_j,m_{j+1}\) (with \(t_L\) in place of \(m_{L+1}\)) either straight or by a pair below and a pair above. This is a tile at the even position \(j-1\). The crossing of the lower line at \(j=1\) is connected on the left with \(e_b\), hence with \(m_1\), since the crossing of the upper line at \(1\) is left--bottom. One of its resolutions joins \(b_1\) to \(m_2\) and closes a loop through \(m_1\) and \(e_b\). The other one joins \(b_1\) through \(e_b\) and \(m_1\) to \(m_2\). So in both cases \(b_1\) is joined to \(m_2\), and the loop has weight \(1\). After the lower line the strands \(1,\dots,L\) are therefore \(m_2,m_3,\dots,m_L,t_L\), and the lower line has applied the even row. In the same way the upper line at even \(j\) receives \(t_{j-1}\) from the left and sends its right end to \(m_{j+1}\). It joins \(m_j,m_{j+1}\) to \(t_{j-1},t_j\), which is a tile at the odd position \(j-1\). This is the odd row, and \(t(\zeta;z^\circ)=T\).

By \eqref{eq:eigen} we have \(T\Psi(z^\circ)=\Psi(z^\circ)\), so \(\Psi(z^\circ)\) is a multiple of \(\pi\) by Lemma~\ref{le:pi}, and the factor is the sum of the components, which is \(\chi_L(x)\). It is not zero if \(\Psi(z^\circ)\ne0\). For this we look at the component \eqref{eq:base}. Its factors are of the form \(k(a,b)\) with \(a^2=\ee^{\ii\alpha}\), \(b^2=\ee^{\ii\beta}\) and \(\alpha,\beta\in\{\frac\pi6,-\frac\pi6\}\). So \eqref{eq:k} gives
\[
 k(a,b)=2\cos\bigl(\tfrac{4\pi}3-\alpha\bigr)-2\cos\beta\in\{-2\sqrt3,-\sqrt3\},
\]
so the product is not zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:exact}]
For \(n=0\) both sides are \(1\). Let \(n\ge1\) and \(L=2n+1\). Since \(L+1\) is even, \(L+1-j\) has the parity of \(j\), and the reversed sequence \((z_L,\dots,z_1)\) at \(z^\circ\) is \(z^\circ\) itself. So \eqref{eq:PL} and Lemma~\ref{le:stag} give \(P_L(z^\circ)=\sum_{\alpha,\beta}\pi(\alpha)\pi(\beta)\Xi(\alpha,\beta)\), which is \(h_n\) by Lemma~\ref{le:pi}. By Proposition~\ref{pr:first}, the invariance of the characters under inversion of single variables and \eqref{eq:Fchi}, \(P_L(z^\circ)=F_{L-1}F_{L+1}/F_L^2\).
\end{proof}

We note that \(F_M\ne0\) for all \(M\ge0\). For odd \(M\) this is part of Lemma~\ref{le:stag}, and for even \(M\) it follows from Theorem~\ref{th:exact}, since \(h_n>0\).

\section{Sharp asymptotics}\label{sec:sharp}

In this section \(\theta_0=\frac\pi6\) and \(M\ge2\). Constants \(C,c>0\) do not depend on \(M\). Put
\[
 \sigma=(-1)^{M+1},\qquad \nu=\begin{cases}2/3&M\text{ odd},\\1/3&M\text{ even}.\end{cases}
\]

\subsection{Reduction to one function}\label{ssec:onefun}

Let \(W_M\) and \(W_M^\circ\) be the determinants in the numerator and in the denominator of \eqref{eq:F}. They are Wronskians at \(\theta_0\), and \(W_M\ne0\) for all \(M\) by the remark at the end of Section~\ref{sec:exact}. So there is exactly one function
\[
 f(\theta)=\sin(n_M\theta)+\sum_{j<M}c_j\sin(n_j\theta)
\]
that vanishes at \(\theta_0\) to order \(M-1\) at least. Replacing the last column of \(W_M\) by the derivatives of \(f\) gives \(W_M=f^{(M-1)}(\theta_0)W_{M-1}\). For the frequencies \(1,\dots,M\) the corresponding function is \(\sin\theta\,(2\cos\theta-2\cos\theta_0)^{M-1}\), since it is a combination of \(\sin\theta,\dots,\sin(M\theta)\) with coefficient \(1\) at \(\sin(M\theta)\). Its derivative of order \(M-1\) at \(\theta_0\) is \((M-1)!\,(-2\sin\theta_0)^{M-1}\sin\theta_0=\frac12(-1)^{M-1}(M-1)!\). Hence
\begin{equation}\label{eq:FF}
 \frac{F_M}{F_{M-1}}=2(-1)^{M-1}\,\frac{f^{(M-1)}(\theta_0)}{(M-1)!}.
\end{equation}
The function \(f\) is odd. Since \(1+2\cos(2\pi n/3)=0\) for \(3\nmid n\), it satisfies
\begin{equation}\label{eq:three}
 f(\theta)+f\bigl(\theta+\tfrac{2\pi}3\bigr)+f\bigl(\theta-\tfrac{2\pi}3\bigr)=0 .
\end{equation}
We compare \(f\) with
\[
 g(\theta)=\bigl(\sqrt2\cos\tfrac{3\theta}2-1\bigr)^{M-1}\sin\tfrac{3\theta}4 .
\]
In the closed strip \(\abs{\Re\theta}\le\frac{2\pi}3\) the zeros of \(g\) are \(\pm\theta_0\), of order \(M-1\), and \(0\), which is simple. The odd function \(f\) vanishes at these points at least to the same order. So \(U=f/g\) is analytic in a neighbourhood of the closed strip, and it is even. We use the variable \(s=\ee^{3\ii\theta/2}\), which maps the open strip \(\abs{\Re\theta}<\frac{2\pi}3\) onto \(\C\setminus(-\infty,0]\), and write \(U(s)\). Then \(U(1/s)=U(s)\), and \(U\) is real on \((0,\infty)\), where \(\theta\) is imaginary and \(f\) and \(g\) are both imaginary. For \(t>0\) let
\begin{equation}\label{eq:r}
 r(t)=\Bigl(\frac{\sqrt2\,v-1}{\sqrt2\,v+1}\Bigr)^{M-1}\frac{1-t}{1+t},\qquad v=\frac12\Bigl(t+\frac1t\Bigr).
\end{equation}

\begin{lemma}\label{le:jump}
\emph{(i)} \(U\) has analytic boundary values on both sides of \((-\infty,0)\), and
\[
 U(-t+\ii0)-U(-t-\ii0)=-\ii\sigma\,r(t)U(t),\qquad t>0 .
\]
\emph{(ii)} For fixed \(M\), \(U(s)=O(\abs s^{1/2-\nu})\) as \(s\to0\), uniformly up to the cut, and \(U(s)=2^{(M-1)/2}s^{1/2-\nu}(1+O(s^{2/3}))\) as \(s\to0\) along \((0,\infty)\).
\end{lemma}
\begin{proof}
(i) The first statement holds because \(U\) is analytic near the closed strip. We have \(g(\theta\pm\frac{2\pi}3)=\pm(-1)^{M-1}(\sqrt2\cos\frac{3\theta}2+1)^{M-1}\cos\frac{3\theta}4\). With \eqref{eq:three}
\[
 U\bigl(\theta+\tfrac{2\pi}3\bigr)-U\bigl(\theta-\tfrac{2\pi}3\bigr)=\frac{(-1)^M f(\theta)}{(\sqrt2\cos\frac{3\theta}2+1)^{M-1}\cos\frac{3\theta}4}
 =(-1)^M U(\theta)\Bigl(\frac{\sqrt2\cos\frac{3\theta}2-1}{\sqrt2\cos\frac{3\theta}2+1}\Bigr)^{M-1}\tan\tfrac{3\theta}4 .
\]
Let \(\theta=\ii\tau\) with real \(\tau\), and \(t=\ee^{-3\tau/2}\). Then \(\theta\) corresponds to \(s=t\), \(\cos\frac{3\theta}2=v\) and \(\tan\frac{3\theta}4=\ii\frac{1-t}{1+t}\). The points \(\theta\pm\frac{2\pi}3\) correspond to \(-t\pm\ii0\), because \(s=t\,\ee^{\pm\ii\pi}\).

(ii) We have \(n_M=\frac{3M}2-1\) for even \(M\) and \(n_M=\frac{3M-1}2\) for odd \(M\), so in both cases \(n_M-\frac32(M-1)-\frac34=\frac32(\nu-\frac12)\). As \(\Im\theta\to+\infty\) in the closed strip, \(\abs f\le C_M\ee^{n_M\Im\theta}\) and \(\abs g\ge c_M\ee^{(\frac32(M-1)+\frac34)\Im\theta}\), and \(\abs s=\ee^{-\frac32\Im\theta}\). This gives the bound. For \(\theta=\ii\tau\), \(\tau\to\infty\), the leading terms of \(f\) and \(g\) are \(\frac{\ii}2\ee^{n_M\tau}\) and \(\frac\ii2(2^{-1/2}\ee^{3\tau/2})^{M-1}\ee^{3\tau/4}\). The relative corrections are \(O(\ee^{-\tau})=O(s^{2/3})\).
\end{proof}

\subsection{An integral equation}\label{ssec:inteq}

\begin{lemma}\label{le:inteq}
There is a real number \(c_M\ne0\) such that for \(s\in\C\setminus(-\infty,0]\)
\begin{equation}\label{eq:inteq}
 U(s)=c_M+\frac\sigma{2\pi}\int_0^1r(t)U(t)\Bigl[\frac1{t+s}+\frac s{1+ts}\Bigr]\dd t .
\end{equation}
\end{lemma}
\begin{proof}
Let \(I(s)\) be the second term on the right, and \(J(s)=\int_0^1r(t)U(t)\frac{\dd t}{t+s}\). Since \(\frac s{1+ts}=\frac1{t+1/s}\), we have \(I(s)=\frac\sigma{2\pi}(J(s)+J(1/s))\) and \(I(1/s)=I(s)\).

\emph{Jump.} The boundary values of \(J\) satisfy \(J(-x+\ii0)-J(-x-\ii0)=-2\pi\ii\,r(x)U(x)\) for \(0<x<1\), and \(J\) is analytic at \(-x\) for \(x>1\). So for \(0<x<1\) the jump of \(I\) at \(-x\) is \(-\ii\sigma r(x)U(x)\). For \(x>1\) the point \(1/s\) approaches \(-1/x\) from the other side, and the jump is \(+\ii\sigma r(1/x)U(1/x)=-\ii\sigma r(x)U(x)\), because \(r(1/x)=-r(x)\). By Lemma~\ref{le:jump} \(U-I\) has no jump on \((-\infty,0)\setminus\{-1\}\). The boundary values are continuous there, so \(U-I\) extends analytically to \(\C\setminus\{0,-1\}\). At \(s=-1\) the density \(rU\) of \(J\) vanishes at the end point \(t=1\), since \(r(1)=0\). So \(I\) is bounded near \(-1\), as is \(U\), and the singularity is removable.

\emph{Growth.} The function \(rU\) is analytic in \(\{\abs t<1,\ \abs{\arg t}<\pi\}\), because \(\sqrt2v+1=0\) only for \(t=\ee^{\pm3\pi\ii/4}\), and \(1+t\ne0\). By Lemma~\ref{le:jump}(ii) it is \(O(\abs t^{-1/6})\) at \(0\). Let \(0\le\arg s\le\pi\). Then \(-s\) lies in the closed lower half-plane, and we may replace the part \([0,\frac12]\) of the path of integration by the segment \([0,\frac12\ee^{\ii\pi/4}]\) followed by an arc of the circle \(\abs t=\frac12\). On the segment \(\abs{t+s}\ge c(\abs t+\abs s)\). So \(\abs{J(s)}\le C_M\int_0^{1/2}\frac{\varrho^{-1/6}}{\varrho+\abs s}\dd\varrho+C_M=O(\abs s^{-1/6})\) as \(s\to0\), uniformly up to the cut. For \(-\pi\le\arg s\le0\) rotate in the other direction. Moreover \(J(1/s)\) is bounded for \(\abs s\le\frac12\). So \(U-I=O(\abs s^{-1/6})\) at \(0\) and, by the symmetry \(s\mapsto1/s\), \(U-I=O(\abs s^{1/6})\) at \(\infty\). An analytic function on \(\C\setminus\{0\}\) with these bounds is constant. The constant \(c_M\) is real because \(U\) and \(I\) are real on \((0,\infty)\).

\emph{\(c_M\ne0\).} Let \(\mathcal T\) be the operator \(\varphi\mapsto\frac1{2\pi}\int_0^1r(t)\varphi(t)[\frac1{t+s}+\frac s{1+ts}]\dd t\) on \(L^2(0,1)\). By Hilbert's inequality \cite[Theorem~316]{HLP} the kernel \(\frac1{t+s}\) has norm at most \(\pi\). The kernel \(\frac s{1+ts}\) has the Hilbert--Schmidt norm
\[
 \Bigl(\int_0^1\!\!\int_0^1\frac{s^2\,\dd t\,\dd s}{(1+ts)^2}\Bigr)^{1/2}=\Bigl(\int_0^1\frac{s^2}{1+s}\dd s\Bigr)^{1/2}=\bigl(\log2-\tfrac12\bigr)^{1/2}<0.44 .
\]
Since \(0\le r\le1\) on \((0,1)\), the norm of \(\mathcal T\) is at most \((\pi+0.44)/(2\pi)<0.58\). By Lemma~\ref{le:jump}(ii) \(U\in L^2(0,1)\). If \(c_M=0\), then \(U=\sigma\mathcal TU\) on \((0,1)\), so \(U=0\) and \(f=0\), which is false.
\end{proof}

\subsection{The scaling limit}\label{ssec:bessel}

Let \(K_\nu\) be the modified Bessel function and
\begin{equation}\label{eq:H}
 H(x)=\Bigl(\frac x\pi\Bigr)^{1/2}\ee^{x/2}K_\nu\Bigl(\frac x2\Bigr).
\end{equation}

\begin{lemma}\label{le:bessel}
For \(x>0\)
\[
 H(x)=1+\frac\sigma{2\pi}\int_0^\infty\frac{\ee^{-y}H(y)}{x+y}\dd y,
\]
and \(H(x)=\eta_\nu x^{1/2-\nu}(1+O(x^{2/3}))\) as \(x\to0\), with \(\eta_\nu=\dfrac{4^\nu\Gamma(\nu)}{2\sqrt\pi}\).
\end{lemma}
\begin{proof}
The function \(H\) is analytic in \(\C\setminus(-\infty,0]\). As \(x\to0\) it is \(O(\abs x^{1/2-\nu})\). As \(\abs x\to\infty\) it tends to \(1\), uniformly up to the cut, because \(K_\nu(z)=(\frac\pi{2z})^{1/2}\ee^{-z}(1+O(1/\abs z))\) uniformly for \(\abs{\arg z}\le\pi\) \cite[10.40.2]{DLMF}. From \(K_\nu(z\ee^{\pm\ii\pi})=\ee^{\mp\ii\nu\pi}K_\nu(z)\mp\ii\pi I_\nu(z)\) \cite[10.34.2]{DLMF} we get for \(x>0\)
\[
 H(-x+\ii0)-H(-x-\ii0)=\ii\Bigl(\frac x\pi\Bigr)^{1/2}\ee^{-x/2}\,2\cos(\nu\pi)K_\nu\Bigl(\frac x2\Bigr)=2\ii\cos(\nu\pi)\,\ee^{-x}H(x)=-\ii\sigma\,\ee^{-x}H(x),
\]
since \(2\cos\frac{2\pi}3=-1\) and \(2\cos\frac\pi3=1\). The integral on the right side of the claim has the same jump. By the rotation of the path from the proof of Lemma~\ref{le:inteq}, now of the whole half-line, it is \(O(\abs x^{-1/6})\) at \(0\) and \(O(1/\abs x)\) at \(\infty\), uniformly up to the cut. So the difference of the two sides extends analytically to \(\C\setminus\{0\}\), the singularity at \(0\) is removable, and the difference vanishes at \(\infty\). It is therefore zero. The behaviour at \(0\) follows from \(K_\nu(z)=\frac12\Gamma(\nu)(\frac z2)^{-\nu}(1+O(z^{2\nu})+O(z^2))\) and the factor \(\ee^{x/2}\). This gives the relative error \(O(x^{2/3})\) for \(\nu=\frac13\) and \(O(x)\) for \(\nu=\frac23\).
\end{proof}

\subsection{Error bounds}\label{ssec:errors}

Let \(\lambda=2\sqrt2\,(M-1)\). We rescale \(x=\lambda s\), \(y=\lambda t\), and put
\[
 \hat r(y)=r(y/\lambda),\qquad D(x)=\frac{U(x/\lambda)}{c_M}-H(x),\qquad0<x<\lambda .
\]

\begin{lemma}\label{le:rhat}
For \(0<y<\lambda\) we have \(0\le\hat r(y)\le\ee^{-y/2}\) and \(\abs{\hat r(y)-\ee^{-y}}\le\frac C\lambda(y+y^3)\ee^{-y/2}\).
\end{lemma}
\begin{proof}
With \(b=\sqrt2\,t/(1+t^2)\) the first factor in \eqref{eq:r} is \((\frac{1-b}{1+b})^{M-1}=\exp(-2(M-1)\artanh b)\). For \(0<t<1\) we have \(\artanh b\ge b\ge t/\sqrt2\), so the exponent is at most \(-\sqrt2(M-1)t=-y/2\). Moreover \(b\le1/\sqrt2\) and \(\abs{\artanh b-\sqrt2t}\le Ct^3\), so the exponent differs from \(-y\) by at most \(C\lambda t^3=C\lambda^{-2}y^3\). The factor \(\frac{1-t}{1+t}\) lies in \([1-2t,1]\).
\end{proof}

We divide \eqref{eq:inteq} by \(c_M\), rescale and subtract Lemma~\ref{le:bessel}. This gives
\begin{equation}\label{eq:D}
 D=G_0+\sigma\hat{\mathcal T}D,\qquad \hat{\mathcal T}D(x)=\frac1{2\pi}\int_0^\lambda\hat r(y)D(y)\Bigl[\frac1{x+y}+\frac x{\lambda^2+xy}\Bigr]\dd y,
\end{equation}
\[
 2\pi\sigma G_0(x)=\int_0^\lambda\frac{(\hat r(y)-\ee^{-y})H(y)}{x+y}\dd y+\int_0^\lambda\hat r(y)H(y)\frac{x\,\dd y}{\lambda^2+xy}-\int_\lambda^\infty\frac{\ee^{-y}H(y)}{x+y}\dd y .
\]
By Lemma~\ref{le:rhat} and \(H(y)=O(1+y^{-1/6})\) the three integrals are bounded by \(\frac C{\lambda(1+x)}\), \(\frac{Cx}{\lambda^2}\) and \(C\ee^{-\lambda/2}\).

\begin{lemma}\label{le:L2}
\(\norm{\hat r^{1/2}D}_{L^2(0,\lambda)}\le C/\lambda\), and \(\norm D_{L^2(0,1)}\le C/\lambda\).
\end{lemma}
\begin{proof}
The function \(u=\hat r^{1/2}D\) satisfies \(u=\hat r^{1/2}G_0+\sigma\hat{\mathcal T}'u\), where \(\hat{\mathcal T}'\) has the kernel \(\frac1{2\pi}\hat r(x)^{1/2}[\frac1{x+y}+\frac x{\lambda^2+xy}]\hat r(y)^{1/2}\) on \(L^2(0,\lambda)\). By the scaling \(x=\lambda s\) and the bounds in the proof of Lemma~\ref{le:inteq} its norm is at most \(0.58\). Since \(\hat r(x)^{1/2}\le\ee^{-x/4}\), the bounds for \(G_0\) give \(\norm{\hat r^{1/2}G_0}\le C/\lambda\). This proves the first claim. For the second one, \(\hat r\ge c\) on \((0,1)\) when \(\lambda\) is large. For the finitely many other values of \(M\) the claim is trivial, because \(D\in L^2(0,1)\).
\end{proof}

\begin{lemma}\label{le:s0}
At \(s_0=\ee^{\ii\pi/4}\), the point that corresponds to \(\theta_0\), we have \(U(s_0)=c_M(1+O(1/M))\).
\end{lemma}
\begin{proof}
For \(t>0\) both \(\abs{t+s_0}\) and \(\abs{1+ts_0}\) are at least \(1\). So \eqref{eq:inteq} gives
\[
 \Bigl|\frac{U(s_0)}{c_M}-1\Bigr|\le C\int_0^1r(t)\Bigl|\frac{U(t)}{c_M}\Bigr|\dd t=\frac C\lambda\int_0^\lambda\hat r(y)\bigl|H(y)+D(y)\bigr|\dd y\le\frac C\lambda .\qedhere
\]
\end{proof}

\begin{proposition}\label{pr:cM}
As \(M\to\infty\),
\[
 c_M=2^{(M-1)/2}\,\frac{\lambda^{\nu-1/2}}{\eta_\nu}\Bigl(1+O\bigl(\tfrac1M\bigr)\Bigr)
 =2^{\frac{M-1}2+\frac14-\frac\nu2}\,\frac{\sqrt\pi}{\Gamma(\nu)}\,M^{\nu-\frac12}\Bigl(1+O\bigl(\tfrac1M\bigr)\Bigr).
\]
\end{proposition}
\begin{proof}
Let \(\beta=\nu-\frac12=\frac\sigma6\). By Lemma~\ref{le:jump}(ii) and Lemma~\ref{le:bessel}, for each \(M\),
\begin{equation}\label{eq:ell}
 D(x)=\ell x^{-\beta}+O(x^{-\beta+2/3})\quad(x\to0),\qquad\ell=\frac{2^{(M-1)/2}\lambda^\beta}{c_M}-\eta_\nu .
\end{equation}
We show that \(\abs\ell\le C/\lambda\). This gives the first formula, and the second one follows from \(\lambda=2\sqrt2(M-1)\) and the value of \(\eta_\nu\).

Let \(D_1=D\,\1_{(0,1)}\) and \(Q(x)=\frac\sigma{2\pi}\int_0^1\frac{D(y)}{x+y}\dd y\) for \(x>0\). Let \(G=D-Q\) on \((0,1)\) and \(G=-Q\) on \((1,\infty)\), so \(D_1=Q+G\) on \((0,\infty)\). For a function \(\varphi\) on \((0,\infty)\) let \(\varphi^*(z)=\int_0^\infty\varphi(x)x^{z-1}\dd x\). Since \(\int_0^\infty\frac{x^{z-1}}{x+y}\dd x=\frac{\pi y^{z-1}}{\sin\pi z}\) for \(0<\Re z<1\), we have on the line \(\Re z=\frac12\)
\begin{equation}\label{eq:mellin}
 D_1^*(z)\Bigl(1-\frac\sigma{2\sin\pi z}\Bigr)=G^*(z).
\end{equation}

\emph{Bounds for \(G\).} By \eqref{eq:D}, on \((0,1)\)
\[
 G(x)=G_0(x)+\frac\sigma{2\pi}\Bigl\{\int_0^1\frac{(\hat r(y)-1)D(y)}{x+y}\dd y+\int_1^\lambda\frac{\hat r(y)D(y)}{x+y}\dd y+\int_0^\lambda\hat r(y)D(y)\frac{x\,\dd y}{\lambda^2+xy}\Bigr\}.
\]
Since \(\abs{\hat r(y)-1}\le Cy\) on \((0,1)\), Lemma~\ref{le:L2} gives \(\abs G\le C/\lambda\) on \((0,1)\). All integrands have limits as \(x\to0\). So \(G\) has a limit \(G(0)\), and
\begin{equation}\label{eq:hoelder}
 \abs{G(x)-G(0)}\le\frac C\lambda\,x^{1/2},\qquad0<x<1 .
\end{equation}
For this we use \(\frac1y-\frac1{x+y}=\frac x{y(x+y)}\). The first integral in the braces changes by at most \(Cx\int_0^1\frac{\abs{D(y)}}{x+y}\dd y\le Cx\norm D_{L^2(0,1)}\,x^{-1/2}\), the other two by at most \(Cx/\lambda\). In \(G_0\) the first integral changes by at most \(\frac{Cx}\lambda\int_0^\infty\frac{(1+y^2)\ee^{-y/2}(1+y^{-1/6})}{x+y}\dd y\le\frac C\lambda x^{1/2}\), and the other two by at most \(Cx/\lambda\). Finally \(\abs{Q(x)}\le\frac C{\lambda x}\) for \(x>1\).

\emph{Odd \(M\).} Here \(\sigma=1\) and \(\beta=\frac16\). By \eqref{eq:ell} \(D_1^*\) is analytic for \(\Re z>\frac16\) and has a simple pole at \(\frac16\) with residue \(\ell\). The bounds for \(G\) show that \(G^*\) is analytic for \(0<\Re z<1\), so \eqref{eq:mellin} extends to this strip. The factor of \(D_1^*\) has a zero at \(\frac16\) with derivative \(\frac{\pi\cos(\pi/6)}{2\sin^2(\pi/6)}=\pi\sqrt3\). So \(\pi\sqrt3\,\ell=G^*(\frac16)=O(1/\lambda)\).

\emph{Even \(M\).} Here \(\sigma=-1\) and \(\beta=-\frac16\). Now \(D_1^*\) is analytic for \(\Re z>-\frac16\) and has a simple pole at \(-\frac16\) with residue \(\ell\). By \eqref{eq:hoelder}
\[
 G^*(z)=\int_0^1\bigl(G(x)-G(0)\bigr)x^{z-1}\dd x+\frac{G(0)}z-\int_1^\infty Q(x)x^{z-1}\dd x
\]
extends \(G^*\) to a meromorphic function on \(-\frac12<\Re z<1\), whose only pole is at \(0\), and \eqref{eq:mellin} extends to \(-\frac12<\Re z<1\) as an identity of meromorphic functions. The factor \(1+\frac1{2\sin\pi z}\) of \(D_1^*\) has a zero at \(-\frac16\) with derivative \(-\frac{\pi\cos(\pi/6)}{2\sin^2(\pi/6)}=-\pi\sqrt3\). So \(-\pi\sqrt3\,\ell=G^*(-\frac16)\), and the last display bounds this by \(C/\lambda\).
\end{proof}

\subsection{End of the proof}\label{ssec:end}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
The derivative of \(\sqrt2\cos\frac{3\theta}2-1\) at \(\theta_0\) is \(-\frac32\), and \(\sin\frac{3\theta_0}4=\sin\frac\pi8\). So \(f=Ug\) gives \(f^{(M-1)}(\theta_0)/(M-1)!=(-\frac32)^{M-1}\sin(\frac\pi8)\,U(s_0)\). With \eqref{eq:FF} and Lemma~\ref{le:s0},
\begin{equation}\label{eq:ratio}
 \frac{F_M}{F_{M-1}}=2\sin\bigl(\tfrac\pi8\bigr)\bigl(\tfrac32\bigr)^{M-1}c_M\Bigl(1+O\bigl(\tfrac1M\bigr)\Bigr).
\end{equation}
Let \(L=2n+1\). By Theorem~\ref{th:exact}, and Proposition~\ref{pr:cM} with \(\nu=\frac13\) for \(M=L+1\) and \(\nu=\frac23\) for \(M=L\),
\[
 h_n=\frac{F_{L+1}}{F_L}\cdot\frac{F_{L-1}}{F_L}=\frac32\cdot\frac{c_{L+1}}{c_L}\Bigl(1+O\bigl(\tfrac1L\bigr)\Bigr)
 =\frac32\cdot2^{\frac12+\frac16}\,\frac{\Gamma(2/3)}{\Gamma(1/3)}\,L^{-1/3}\Bigl(1+O\bigl(\tfrac1L\bigr)\Bigr).
\]
Since \(L^{-1/3}=(2n)^{-1/3}(1+O(1/n))\), the constant is \(\frac32\cdot2^{2/3}\cdot2^{-1/3}\,\Gamma(\frac23)/\Gamma(\frac13)=C_0\).
\end{proof}

\section{Changing the inner end}\label{sec:mixing}

\subsection{Conventions}\label{ssec:conv}

Constants \(c,C,c_i>0\) are absolute. Let \(E(\Lambda_n)\) be the set of edges with both ends in \(\Lambda_n\). Events are increasing if opening edges preserves them, and increasing events are positively correlated (FKG inequality). We use the crossing estimates of Russo, Seymour and Welsh \cite{Russo,SW} in the following form. For every \(k\) there is \(c(k)>0\) such that a rectangle of the lattice with side lengths \(a\) and \(b\), \(a\le k(b+1)\), has an open crossing in the direction of the side \(a\) with probability at least \(c(k)\). By duality, if \(1\le a\) and \(b\le ka\), it has no such crossing with probability at least \(c(k)\), where \(c(k)\) may have to be reduced.

For \(0\le m<n\) let \(S(m,n)\) be the graph \(\Lambda_n\) without the vertices of \(\Lambda_m\). An \emph{arc} in \(S(m,n)\) is a simple open path in \(S(m,n)\) from \(\{0\}\times[m+1,n]\) to \(\{0\}\times[-n,-m-1]\). Every path in \(\HH\) from \(\Lambda_m\) to a point outside \(\Lambda_n\) visits every arc in \(S(m,n)\). The same holds for paths from \(\Lambda_m\) to \(\partial\Lambda_n\), since every point of \(\partial\Lambda_n\) has a neighbour in \(\HH\setminus\Lambda_n\). By the FKG inequality and three crossings of rectangles, \(S(m,2m)\) contains an arc with probability at least \(c_1\), for all \(m\ge1\).

\emph{The outermost arc.} For an arc \(\alpha\) let \([\alpha]\) be the closed Jordan domain bounded by \(\alpha\) and by a fixed curve in \(\{x<0\}\) which joins the ends of \(\alpha\) through the line \(x=-1\). To be definite, take the horizontal segments from the two ends to \(x=-1\) and the vertical segment between them. All domains \([\alpha]\) contain \(\Lambda_m\) in their interior. For two arcs \(\alpha\) and \(\alpha'\) the boundaries of \([\alpha]\) and \([\alpha']\) are two cycles that have the segment from \((-1,-m)\) to \((-1,m)\) in common. So their union is a planar graph without a cut vertex, and the boundary of its unbounded face is a cycle. In \(\{x<0\}\) this cycle consists of three sides of a rectangle, and the rest of it is again an arc, made of edges of the two arcs. Its domain contains the domains of both. So among the finitely many arcs in \(S(m,2m)\) there is one whose domain contains the domains of all others. This is the outermost arc \(\gamma\). A vertex of \(\HH\) is \emph{strictly inside} \(\gamma\) if it is not on \(\gamma\) and lies in \([\gamma]\). Let \(\Ein(\gamma)\) be the set of the edges of \(\HH\) with at least one end strictly inside \(\gamma\). We use the following facts.
\begin{enumerate}
\item[(O1)] For a given path \(\gamma\), the event that \(\gamma\) is the outermost arc of \(S(m,2m)\) depends only on edges of \(S(m,2m)\) that are not in \(\Ein(\gamma)\).
\item[(O2)] \(E(\Lambda_m)\subset\Ein(\gamma)\subset E(\Lambda_{2m})\), and every edge of \(E(\Lambda_{2m})\setminus\Ein(\gamma)\) is an edge of \(S(m,2m)\).
\item[(O3)] A path from \(\Lambda_m\) to a point that is not strictly inside \(\gamma\) visits \(\gamma\). Up to its first visit it uses only edges of \(\Ein(\gamma)\). After its last visit to \(\gamma\) a path that ends at a point not strictly inside \(\gamma\) uses no edge of \(\Ein(\gamma)\).
\end{enumerate}
For (O1) suppose that the edges of \(\gamma\) are open and that there is an arc \(\alpha\) whose domain is not contained in \([\gamma]\). The arc that we obtained above from \(\alpha\) and \(\gamma\) has a larger domain than \(\gamma\). It lies on the boundary of \([\alpha]\cup[\gamma]\), and every vertex strictly inside \(\gamma\) is an interior point of \([\gamma]\). So this arc has no edge in \(\Ein(\gamma)\). Hence \(\gamma\) is the outermost arc if and only if its edges are open and there is no open arc without edges of \(\Ein(\gamma)\) that has a larger domain. For (O2) recall that \(\Lambda_m\) lies strictly inside \(\gamma\), so an edge with an end in \(\Lambda_m\) is in \(\Ein(\gamma)\). (O3) holds because \([\gamma]\) is bounded by a Jordan curve whose part in \(\{x\ge0\}\) is \(\gamma\).

\subsection{Ratio mixing}\label{ssec:mix}

A \emph{datum} \(\Theta\) at scale \(n\) consists of a non-empty set \(T\subset\HH\setminus\Lambda_n\) and a configuration on the edges that are not in \(E(\Lambda_n)\). We write \(\PP_\Theta\) for the law in which the edges outside \(E(\Lambda_n)\) are fixed in this way and the edges of \(E(\Lambda_n)\) are random. For \(n\ge4m\) let \(\Gamma_m(\Theta)\) be the \(\PP_\Theta\)-probability that \(T\) is joined to \(\Lambda_{4m}\) by an open path without edges of \(E(\Lambda_{4m})\).

Fix an integer \(u\ge1\) and non-empty sets \(A,B\subset\Lambda_u\). For a datum \(\Theta\) at scale \(n\ge u\) with \(\PP_\Theta(B\lr T)>0\) let
\[
 \varphi(\Theta)=\frac{\PP_\Theta(A\lr T)}{\PP_\Theta(B\lr T)} .
\]
This is positive, because \(A\lr T\) holds as well if all edges of \(E(\Lambda_n)\) are open and \(B\lr T\) is possible. Let \(I_n\) be the smallest closed interval that contains \(\varphi(\Theta)\) for all such data at scale \(n\).

\begin{proposition}\label{pr:mix}
For \(n=8^{j+1}u\), \(j\ge0\), we have \(0<\min I_n\) and \(\max I_n\le(1+C(u/n)^c)\min I_n\). The constants do not depend on \(A\), \(B\) and \(u\).
\end{proposition}
\begin{proof}
Let \(n<n'\). Given a datum \(\Theta\) at scale \(n'\), reveal the edges of \(E(\Lambda_{n'})\setminus E(\Lambda_n)\). This gives a random datum \(\Theta'\) at scale \(n\). If \(\PP_{\Theta'}(B\lr T)=0\), then \(\PP_{\Theta'}(A\lr T)=0\) by the same argument. So \(\varphi(\Theta)\) is the average of \(\varphi(\Theta')\) over the other \(\Theta'\), with weights proportional to \(\PP_{\Theta'}(B\lr T)\). Hence \(I_{n'}\subset I_n\).

\emph{First scale.} Let \(\Theta\) be a datum at scale \(8u\), and let \(p_A\) be the probability that \(A\) is joined to \(\partial\Lambda_{2u}\) in \(\Lambda_{2u}\). An open path from \(A\) to \(T\) contains a path in \(\Lambda_{2u}\) from \(A\) to \(\partial\Lambda_{2u}\) and a path from \(\Lambda_{4u}\) to \(T\) without edges of \(E(\Lambda_{4u})\). These two events depend on disjoint sets of edges, so \(\PP_\Theta(A\lr T)\le p_A\Gamma_u(\Theta)\). On the other hand, \(A\lr T\) holds if the following increasing events occur. \(A\) is joined to \(\partial\Lambda_{2u}\) in \(\Lambda_{2u}\); \(S(u,2u)\) contains an arc; \([0,8u]\times[-u,u]\) is crossed from left to right; \(S(4u,8u)\) contains an arc; \(T\) is joined to \(\Lambda_{4u}\) without edges of \(E(\Lambda_{4u})\). So \(\PP_\Theta(A\lr T)\ge c_2p_A\Gamma_u(\Theta)\). The same bounds hold for \(B\). Hence \(I_{8u}\subset[c_2,c_2^{-1}]\,p_A/p_B\).

\emph{Contraction.} Let \(m=8^{j+1}u\) with \(j\ge0\), and let \(\Theta\) be a datum at scale \(8m\) with \(\PP_\Theta(B\lr T)>0\). If \(S(m,2m)\) contains an arc, let \(\gamma\) be the outermost one, and let \(\omega_\gamma\) be the pair of \(\gamma\) and the configuration on the edges of \(S(m,2m)\) that are not in \(\Ein(\gamma)\). Let \(p_A(\gamma)\) be the probability that \(A\) is joined to \(\gamma\) by open edges of \(\Ein(\gamma)\), and let \(k(\omega_\gamma)\) be the probability, given \(\omega_\gamma\), that \(\gamma\) is joined to \(\partial\Lambda_{8m}\) by open edges of \(E(\Lambda_{8m})\setminus\Ein(\gamma)\). These numbers do not depend on \(\Theta\). By (O3), given \(\omega_\gamma\), the event \(A\lr T\) occurs if and only if \(A\) is joined to \(\gamma\) in \(\Ein(\gamma)\) and \(\gamma\) is joined to \(T\) without edges of \(\Ein(\gamma)\). By (O1) the edges of \(\Ein(\gamma)\) are still independent and fair given \(\omega_\gamma\). So
\begin{equation}\label{eq:split}
 \PP_\Theta(\omega_\gamma,\,A\lr T)=\PP(\omega_\gamma)\,p_A(\gamma)\,\PP_\Theta\bigl(\gamma\lr T\text{ without }\Ein(\gamma)\mid\omega_\gamma\bigr),
\end{equation}
and the same holds for \(B\). The last factor is at least \(c_1k(\omega_\gamma)\Gamma_m(\Theta)\). Indeed, \(\gamma\) is joined to \(T\) in this way if \(\gamma\) is joined to \(\partial\Lambda_{8m}\) as in the definition of \(k\), if \(S(4m,8m)\) contains an arc, and if \(T\) is joined to \(\Lambda_{4m}\) without edges of \(E(\Lambda_{4m})\). By (O2) these are, given \(\omega_\gamma\), increasing events of the independent edges in \(E(\Lambda_{8m})\setminus E(\Lambda_{2m})\), and the FKG inequality applies. As in the first step, \(\PP_\Theta(B\lr T)\le p\,\Gamma_m(\Theta)\), where \(p\) is the probability that \(B\) is joined to \(\partial\Lambda_m\) in \(\Lambda_m\). Hence
\begin{equation}\label{eq:minor}
 \PP_\Theta(\omega_\gamma\mid B\lr T)\ge c_1\,\mu(\omega_\gamma),\qquad\mu(\omega_\gamma)=\PP(\omega_\gamma)\,p_B(\gamma)\,k(\omega_\gamma)/p,
\end{equation}
and \(\mu\) does not depend on \(\Theta\). Its total mass \(\abs\mu\) is \(p^{-1}\) times the probability that \(S(m,2m)\) contains an arc, that \(B\) is joined to \(\gamma\) in \(\Ein(\gamma)\) and that \(\gamma\) is joined to \(\partial\Lambda_{8m}\) in \(E(\Lambda_{8m})\setminus\Ein(\gamma)\). By (O3) this happens if \(S(m,2m)\) contains an arc and \(B\lr\partial\Lambda_{8m}\). So it happens if \(B\) is joined to \(\partial\Lambda_m\) in \(\Lambda_m\), if \(S(\frac m2,m)\) and \(S(m,2m)\) contain arcs, and if \([0,8m]\times[-\frac m2,\frac m2]\) is crossed from left to right. By the FKG inequality \(\abs\mu\ge c_3\).

By \eqref{eq:split}
\[
 \varphi(\Theta)=\sum_{\omega_\gamma}\PP_\Theta(\omega_\gamma\mid B\lr T)\,\frac{p_A(\gamma)}{p_B(\gamma)}+\sum_{\Theta'}\PP_\Theta(\Theta'\mid B\lr T)\,\varphi(\Theta'),
\]
where \(\Theta'\) runs over the data at scale \(m\) that arise from \(\Theta\) by revealing \(E(\Lambda_{8m})\setminus E(\Lambda_m)\), without an arc in \(S(m,2m)\). Terms with probability \(0\) are left out. Here \(\varphi(\Theta')\in I_m\). Also \(p_A(\gamma)/p_B(\gamma)\in I_m\), because it is an average of \(\varphi\) over data at scale \(m\), with \(T=\gamma\), with all edges outside \(\Ein(\gamma)\) closed and with the edges of \(\Ein(\gamma)\setminus E(\Lambda_m)\) revealed. By \eqref{eq:minor}
\[
 \varphi(\Theta)\in c_1\sum_{\omega_\gamma}\mu(\omega_\gamma)\frac{p_A(\gamma)}{p_B(\gamma)}+\bigl(1-c_1\abs\mu\bigr)I_m .
\]
The first term is the same for all \(\Theta\). So \(\abs{I_{8m}}\le(1-c_1c_3)\abs{I_m}\).

\emph{Conclusion.} For \(n=8^{j+1}u\) we get \(\abs{I_n}\le(1-c_1c_3)^j\abs{I_{8u}}\le(1-c_1c_3)^jc_2^{-2}\min I_{8u}\) and \(\min I_{8u}\le\min I_n\).
\end{proof}

\begin{corollary}\label{co:ratio}
\emph{(i)} Let \(A,B\subset\Lambda_u\) be non-empty, with integers \(u\ge1\) and \(v\ge8u\), and let \(T,T'\subset\HH\setminus\Lambda_v\) be non-empty. Then
\[
 \frac{\PP(A\lr T)}{\PP(B\lr T)}=\Bigl(1+O\bigl((u/v)^c\bigr)\Bigr)\frac{\PP(A\lr T')}{\PP(B\lr T')} .
\]
\emph{(ii)} For every finite non-empty \(B\subset\HH\) there is \(a(B)\in(0,\infty)\) such that \(\PP(B\lr T)/\PP(0\lr T)=a(B)(1+O((u/v)^c))\) for all non-empty \(T\subset\HH\setminus\Lambda_v\), if \(B\subset\Lambda_u\) with integers \(u\ge1\) and \(v\ge8u\). The implied constants do not depend on the sets or on \(u\), \(v\).
\end{corollary}
\begin{proof}
Let \(n\) be the largest number \(8^{j+1}u\) with \(n\le v\), so \(n>v/8\). Averaging over the configuration outside \(E(\Lambda_n)\) as above, we see that both quotients in (i) lie in \(I_n\). For (ii) exchange the names and take the pair \((B,\{0\})\). The intervals \(I_n\) decrease with \(n\), their lower ends are bounded below by a positive number, and their lengths tend to \(0\). So they have exactly one common point \(a(B)\). It is the limit of the quotient and does not depend on the choice of \(u\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:line}]
Take \(T=\{x=R\}\) and \(v=R-1\ge8u\) in Corollary~\ref{co:ratio}(ii). Then \(\PP(B\lr\{x=R\})=a(B)\,h_R\,(1+O((u/R)^c))\). Insert Theorem~\ref{th:sharp}. We may assume \(c\le1\).
\end{proof}

\section{Changing the outer end}\label{sec:shape}

\subsection{Crossings of polygons}\label{ssec:poly}

A \emph{quad} is a closed Jordan domain \(Q\) with two disjoint closed arcs of its boundary, called its marked sides. It is crossed by the percolation on \(\delta\Z^2\) if the union of the open edges, regarded as closed segments, contains a connected set in \(Q\) that meets both marked sides. Map the interior of \(Q\) to the upper half-plane such that the marked sides become \([x_1,x_2]\) and \([x_3,x_4]\), with cyclic order \(x_1,x_2,x_3,x_4\), and let
\[
 \kappa(Q)=\frac{(x_2-x_1)(x_4-x_3)}{(x_3-x_1)(x_4-x_2)}\in(0,1),\qquad
 \cC(\kappa)=\frac{\int_0^\kappa(t(1-t))^{-2/3}\dd t}{\int_0^1(t(1-t))^{-2/3}\dd t} .
\]
This is Cardy's formula \cite{Cardy}. We need it for quads \(Q\) that are bounded by finitely many horizontal and vertical segments, with rational corners and rational end points of the marked sides. We call them \emph{rational quads}.

\begin{proposition}[{\cite[Section~3]{PeiN}}]\label{pr:cardy}
For critical bond percolation on \(\delta\Z^2\) and every rational quad \(Q\), the probability that \(Q\) is crossed converges to \(\cC(\kappa(Q))\) as \(\delta\to0\).
\end{proposition}

See Step~4 of the proof of Theorem~3 in \cite{PeiN} and the last paragraph of that section. There the mesh tends to zero without restriction, so it does no harm if sides of \(Q\) lie on lines of the lattice. This is where the preprint \cite{OAI} enters, see Section~\ref{ssec:inputs}. The function \(\cC\) is continuous and increasing, and
\begin{equation}\label{eq:small}
 \cC(\kappa)=C_1\kappa^{1/3}(1+O(\kappa))\quad(\kappa\to0),\qquad C_1>0 .
\end{equation}

Let \(\cP\) be the set of all closed Jordan domains \(P\subset\{x\ge0\}\) bounded by finitely many horizontal and vertical segments with rational corners, such that \(P\cap\{x=0\}\) is one segment \(J_P\) that contains \(0\) in its interior. Let \(P^\circ\) be the interior of \(P\) relative to \(\{x\ge0\}\), and let \(\Omega_P\) be the union of \(P^\circ\) and its mirror image in the line \(x=0\). This is a simply connected open set. We write \(\rho_P=\rho(\Omega_P)\) for its conformal radius at \(0\), and
\[
 T_R(P)=\{z\in\HH:z/R\notin P^\circ\}.
\]
For rational \(\eps>0\) let \(B_\eps=[0,\eps]\times[-\eps,\eps]\). If \(\eps\) is small, \(B_\eps\subset P^\circ\), and the closure of \(P\setminus B_\eps\) is a rational quad \(Q_\eps(P)\) with the marked sides \(\overline{\partial B_\eps\cap\{x>0\}}\) and \(\overline{\partial P\cap\{x>0\}}\). Let \(p_P(\eps)=\cC(\kappa(Q_\eps(P)))\).

\begin{lemma}\label{le:lattice}
For \(P\in\cP\) and small rational \(\eps>0\), \(\PP(\Lambda_{\lfloor\eps R\rfloor}\lr T_R(P))\to p_P(\eps)\) as \(R\to\infty\).
\end{lemma}
\begin{proof}
Scale the lattice by \(\delta=1/R\). The line \(x=0\) is a line of the lattice for all \(R\), and the crossing of a quad in \(\{x\ge0\}\) uses only edges of \(\delta\HH\). An open path from \(\Lambda_{\lfloor\eps R\rfloor}\) to \(T_R(P)\) contains a crossing of \(Q_\eps(P)\). To see this, take the first point of the path outside \(P^\circ\) and the last point in \(B_\eps\) before it. So the probability in question is at most the probability of this crossing, and its upper limit is at most \(p_P(\eps)\).

For the lower bound let \(\eta>0\) be rational and small. Let \(P_\eta\) be the set of all points of \(\{x\ge0\}\) with sup-norm distance at most \(\eta\) from \(P\). For small \(\eta\) it belongs to \(\cP\), because the corners of \(P\) that are not on \(x=0\) have first coordinates bounded below by a positive number, and sides of \(P\) without a common corner have a positive distance. Suppose that \(Q_{\eps-\eta}(P_\eta)\) is crossed and that \(\eta\ge2\delta\). The open edges of \(\delta\HH\) that meet the crossing contain an open path from a vertex at distance at most \(\delta\) from \(B_{\eps-\eta}\) to a vertex at distance at most \(\delta\) from \(\{x\ge0\}\setminus P_\eta^\circ\). The first vertex is in \(\delta\Lambda_{\lfloor\eps R\rfloor}\), and the second one is outside \(P\). So the lower limit is at least \(p_{P_\eta}(\eps-\eta)\). As \(\eta\to0\) the quads \(Q_{\eps-\eta}(P_\eta)\) converge to \(Q_\eps(P)\), with their boundary curves and marked sides uniformly in a suitable parametrization. By Rad\'o's theorem \cite[Chapter~2]{Pom} the conformal maps from the unit disc, normalized at an interior point, converge uniformly on the closed disc, and so \(\kappa\) converges. Since \(\cC\) is continuous, \(p_{P_\eta}(\eps-\eta)\to p_P(\eps)\).
\end{proof}

\begin{lemma}\label{le:crad}
There is a constant \(C_2>0\) such that for every \(P\in\cP\), as \(\eps\to0\),
\[
 p_P(\eps)=C_2\Bigl(\frac\eps{\rho_P}\Bigr)^{1/3}(1+o(1)).
\]
\end{lemma}
\begin{proof}
Let \(\Sigma=\C\setminus\{\ii y:\abs y\ge1\}\). The map \(z\mapsto2z/(1-z^2)\) is a conformal map from the unit disc onto \(\Sigma\), so \(\Sigma\) has conformal radius \(2\) at \(0\). Let \(\Phi:\Omega_P\to\Sigma\) be the conformal map with \(\Phi(0)=0\) and \(\Phi'(0)>0\). Then \(\Phi'(0)=2/\rho_P\). Both domains are symmetric in the line \(x=0\), and by uniqueness \(\Phi\) commutes with the reflection. So \(\Phi\) maps the interior of \(J_P\) onto \(\{\ii y:\abs y<1\}\) and the interior of \(P\) onto the half-plane \(\C_+=\{x>0\}\). The image \(A_\eps=\Phi(B_\eps)\) satisfies \(A_\eps=\frac{2\eps}{\rho_P}(B_1+o(1))\) with \(B_1=[0,1]\times[-1,1]\), uniformly.

Let \(\Psi_\eps:\C_+\setminus A_\eps\to\C_+\) be the conformal map with \(\Psi_\eps(w)=w+O(1/\abs w)\) at infinity. It maps the boundary of \(A_\eps\) in \(\C_+\) to a segment \(\ii[y_1,y_2]\). We claim that
\[
 y_2-y_1=\frac{2\eps}{\rho_P}(\ell+o(1)),\qquad y_1,y_2\to0,\qquad \Psi_\eps(\pm\ii)\to\pm\ii,
\]
with a constant \(\ell>0\) that belongs to \(B_1\). Put \(s=2\eps/\rho_P\) and \(A'=A_\eps/s\), and let \(\Psi'\) be the map for \(A'\) with the same normalization. Then \(\Psi_\eps(w)=s\Psi'(w/s)\). The inversion \(w\mapsto1/(w+1)\) maps the domains \(\C_+\setminus A'\) to Jordan domains, and their boundary curves converge uniformly to the one for \(B_1\). By Schwarz reflection the maps \(\Psi'\), written in this coordinate on both sides, extend analytically to a fixed neighbourhood of the point that corresponds to \(\infty\), and there they converge with all derivatives. So the normalization is kept in the limit, and the error term \(O(1/\abs w)\) is uniform. Hence by Rad\'o's theorem \cite[Chapter~2]{Pom} the end points of the image of the boundary of \(A'\) under \(\Psi'\) converge to those for \(B_1\). This gives the first two statements. Since \(\Psi'(w)=w+O(1/\abs w)\) for large \(\abs w\), uniformly in \(\eps\), we have \(\Psi_\eps(\pm\ii)=\pm\ii+O(s^2)\).

The map \(\Psi_\eps\circ\Phi\) takes the interior of \(Q_\eps(P)\) to \(\C_+\), its first marked side to \(\ii[y_1,y_2]\) and the second one to the part of the imaginary axis, with \(\infty\), outside the segment between \(\Psi_\eps(-\ii)\) and \(\Psi_\eps(\ii)\). So
\[
 \kappa(Q_\eps(P))=\frac{2(y_2-y_1)}{(1-y_1)(1+y_2)}(1+o(1))=\frac{4\ell\eps}{\rho_P}(1+o(1)),
\]
and the claim follows from \eqref{eq:small} with \(C_2=C_1(4\ell)^{1/3}\).
\end{proof}

\subsection{Comparison of outer boundaries}\label{ssec:outer}

\begin{proposition}\label{pr:poly}
For \(P\in\cP\), as \(R\to\infty\) through the integers,
\[
 \lim_{R\to\infty}\frac{\PP(0\lr T_R(P))}{h_R}=\Bigl(\frac4{\pi\rho_P}\Bigr)^{1/3}.
\]
\end{proposition}
\begin{proof}
\emph{Step 1. Two polygons.} Let \(P,P'\in\cP\). There is \(a>0\) with \([0,a]\times[-a,a]\subset P^\circ\cap P'^\circ\), so \(T_R(P)\) and \(T_R(P')\) are disjoint from \(\Lambda_{\lfloor aR\rfloor}\). By Corollary~\ref{co:ratio}(i) with the sets \(\{0\}\) and \(\Lambda_{\lfloor\eps R\rfloor}\), for small rational \(\eps\) and \(R\ge R(\eps)\),
\[
 \frac{\PP(0\lr T_R(P))}{\PP(0\lr T_R(P'))}=\Bigl(1+O\bigl((\eps/a)^c\bigr)\Bigr)\frac{\PP(\Lambda_{\lfloor\eps R\rfloor}\lr T_R(P))}{\PP(\Lambda_{\lfloor\eps R\rfloor}\lr T_R(P'))} .
\]
Let first \(R\to\infty\) and use Lemma~\ref{le:lattice}, and then \(\eps\to0\) and use Lemma~\ref{le:crad}. So the left side converges to \((\rho_{P'}/\rho_P)^{1/3}\).

\emph{Step 2. Long rectangles.} Let \(P_k=[0,1]\times[-k,k]\) with an integer \(k\ge2\). We show that for \(R\ge4\)
\begin{equation}\label{eq:long}
 h_R\le\PP(0\lr T_R(P_k))\le\bigl(1+C(1-c)^k\bigr)h_R .
\end{equation}
The first inequality holds because \(\{x=R\}\subset T_R(P_k)\). For the second one, suppose that \(0\) is joined to \(T_R(P_k)\) and not to \(\{x=R\}\). Then there is an open path in \(\{0\le x<R\}\) from \(0\) to height \(kR\) or \(-kR\). It contains a path in \(\Lambda_R\) from \(0\) to \(\partial\Lambda_R\), and a vertical crossing of each of the rectangles \([0,R]\times[iR+1,(i+1)R]\), \(1\le i\le k-1\), or of their mirror images. These events depend on disjoint sets of edges, so the probability is at most \(2(1-c)^{k-1}\PP(0\lr\partial\Lambda_R)\). Let \(m=\lfloor R/2\rfloor\). If \(0\) is joined to \(\partial\Lambda_m\) in \(\Lambda_m\), if \(S(\lfloor\frac m2\rfloor,m)\) contains an arc and if \([0,R]\times[-\lfloor\frac m2\rfloor,\lfloor\frac m2\rfloor]\) is crossed from left to right, then \(0\) is joined to \(\{x=R\}\). So \(h_R\ge c\,\PP(0\lr\partial\Lambda_m)\ge c\,\PP(0\lr\partial\Lambda_R)\). This proves \eqref{eq:long}.

\emph{Step 3.} By Step 1 and \eqref{eq:long} all limit points of \(\PP(0\lr T_R(P))/h_R\) lie between \((\rho_{P_k}/\rho_P)^{1/3}\) and \((1+C(1-c)^k)(\rho_{P_k}/\rho_P)^{1/3}\). The rectangles \(\Omega_{P_k}=(-1,1)\times(-k,k)\) increase to the strip \(\{\abs x<1\}\) as \(k\to\infty\). So \(\rho_{P_k}\) increases to the conformal radius of the strip, which is \(\frac4\pi\), because \(z\mapsto\frac4\pi\arctan z\) maps the unit disc onto the strip.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:shape}]
Let \(0<\eta<1\) be rational and \(K=\{z\in(1-\eta)\overline\Omega:x\ge0\}\). This is a compact convex subset of \(\Omega\) that contains a neighbourhood of \(0\) in \(\{x\ge0\}\). Let \(P\) be the union of all closed squares of a fine rational grid that lie in \(\{x\ge0\}\) and meet \(K\), where the grid contains the line \(x=0\). We claim that \(P\in\cP\). Since \(K\) is convex, the squares that meet \(K\) are consecutive in every row and in every column of the grid, and \(P\) is connected and has no holes. If two squares of \(P\) have only a corner in common, a segment in \(K\) between them passes through this corner or through one of the two other squares at the corner. So one of these belongs to \(P\) too, and \(P\) is a Jordan domain. The squares of \(P\) next to the line \(x=0\) are consecutive, so \(P\cap\{x=0\}\) is a segment. For a fine grid \(P\subset\Omega\). The set \((1-\eta)\Omega\cap\{x\ge0\}\) is open in \(\{x\ge0\}\) and contained in \(P\), so it is contained in \(P^\circ\). Hence \(P'=(1-\eta)^{-1}P\) is in \(\cP\), and
\[
 P^\circ\subset\Omega\cap\{x\ge0\}\subset P'^\circ,\qquad T_R(P')\subset\HH\setminus R\,\Omega\subset T_R(P).
\]
By Proposition~\ref{pr:poly} all limit points of \(\PP(0\lr\HH\setminus R\,\Omega)/h_R\) lie between \((4/(\pi\rho_{P'}))^{1/3}\) and \((4/(\pi\rho_P))^{1/3}\). The conformal radius increases with the domain, and it is homogeneous of degree one. So \((1-\eta)\rho(\Omega)\le\rho_P\le\rho(\Omega)\) and \(\rho_{P'}=(1-\eta)^{-1}\rho_P\le(1-\eta)^{-1}\rho(\Omega)\). Letting \(\eta\to0\) we get the limit \((4/(\pi\rho(\Omega)))^{1/3}\). With Theorem~\ref{th:sharp} this proves the theorem for \(B=\{0\}\) and integers \(R\). For general \(B\) multiply by \(a(B)\), using Corollary~\ref{co:ratio}(ii) with \(T=\HH\setminus R\,\Omega\).

For real \(R\) let \(N\) be the integer part of \(R\). Since \(\Omega\) is convex and contains \(0\), we have \(N\Omega\subset R\,\Omega\subset(N+1)\Omega\). So \(\PP(B\lr\HH\setminus R\,\Omega)\) lies between its values at \(N+1\) and at \(N\), and the limit along the integers gives the limit along the real numbers.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:shapes}]
For the unit disc \(\rho=1\). For the square \((-1,1)^2\) let \(K=\int_0^{\pi/2}(1-\frac12\sin^2\phi)^{-1/2}\dd\phi=\frac{\Gamma(1/4)^2}{4\sqrt\pi}\) be the complete elliptic integral of modulus \(1/\sqrt2\). The function \(\operatorname{sn}\) with this modulus maps the square \((-K,K)^2\) conformally onto \(\C\setminus\{t\in\R:\abs t\ge1\}\), and it has derivative \(1\) at \(0\). The image has conformal radius \(2\). So \(K\rho=2\) and \(\frac4{\pi\rho}=\frac{2K}\pi=\frac{\Gamma(1/4)^2}{2\pi^{3/2}}\). For integers \(R\) the events \(\Lambda_r\lr\partial\Lambda_R\) and \(\Lambda_r\lr\{\norm z_\infty\ge R\}\) are the same if \(R>r\).
\end{proof}

\section{Numerical values}\label{sec:numbers}

The numbers here were computed with the script that accompanies the paper. None of the proofs uses them.

\begin{center}
\small
\begin{tabular}{@{}rlll@{}}
\toprule
\(n\) & \(h_n\) & \(n^{1/3}h_n\) & \(n\,(n^{1/3}h_n/C_0-1)\)\\
\midrule
1 & 0.7777777778 & 0.777778 & \(-0.1858\)\\
2 & 0.6736569951 & 0.848755 & \(-0.2230\)\\
3 & 0.6094183527 & 0.878933 & \(-0.2397\)\\
5 & 0.5301027779 & 0.906463 & \(-0.2555\)\\
10 & 0.4314696686 & 0.929573 & \(-0.2690\)\\
20 & 0.3470605634 & 0.942067 & \(-0.2765\)\\
40 & 0.2773656622 & 0.948577 & \(-0.2804\)\\
\bottomrule
\end{tabular}
\end{center}

The last column is consistent with the error bound in Theorem~\ref{th:sharp}. The exact values of \(h_1,h_2,h_3\) agree with those from a transfer matrix that acts on the connections between the points of a row in the strip, and uses neither the loop model nor the characters.

For Corollary~\ref{co:shapes} with \(r=0\) we sampled the cluster of \(0\) and estimated the quotients \(\PP(0\lr\partial\Lambda_R)/h_R\) and \(\PP(0\lr\{\abs z\ge R\})/h_R\), where \(h_R\) was estimated from the same samples. The predicted limits are \((\Gamma(1/4)^2/(2\pi^{3/2}))^{1/3}=1.05682\ldots\) for the box and \((4/\pi)^{1/3}=1.08385\ldots\) for the half-disc. The numbers in parentheses are standard errors in the last digits.

\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
\(R\) & 8 & 16 & 32 & 64\\
\midrule
box & 1.0756(11) & 1.0642(11) & 1.0597(15) & 1.0610(26)\\
half-disc & 1.0889(12) & 1.0829(13) & 1.0846(17) & 1.0839(31)\\
\bottomrule
\end{tabular}
\end{center}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run the computations in Section~\ref{sec:numbers}, carry out separate informal checks of the arguments and of the inputs, and draft the manuscript. These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}
\raggedright
\bibitem{BCL}
I.~Binder, L.~Chayes and H.~K.~Lei.
On the rate of convergence for critical crossing probabilities.
\emph{Ann. Inst. Henri Poincar\'e Probab. Stat.} \textbf{51} (2015), 672--715. \doi{10.1214/13-AIHP589}.

\bibitem{CF}
F.~Camia and Y.~Feng.
Conformal covariance of connection probabilities in the 2D critical FK-Ising model.
\emph{Stochastic Process. Appl.} \textbf{189} (2025), 104734. \doi{10.1016/j.spa.2025.104734}. Cited from \arxiv{2411.01467}v2.

\bibitem{Cardy}
J.~L.~Cardy.
Critical percolation in finite geometries.
\emph{J. Phys. A} \textbf{25} (1992), L201--L206. \doi{10.1088/0305-4470/25/4/009}.

\bibitem{dGP}
J.~de Gier and P.~Pyatov.
Factorised solutions of Temperley--Lieb \(q\)KZ equations on a segment.
\emph{Adv. Theor. Math. Phys.} \textbf{14} (2010), 795--878. \doi{10.4310/ATMP.2010.v14.n3.a2}.

\bibitem{DLMF}
\emph{NIST Digital Library of Mathematical Functions}.
\url{https://dlmf.nist.gov/}. F.~W.~J.~Olver et al., eds.

\bibitem{DGLZ}
H.~Du, Y.~Gao, X.~Li and Z.~Zhuang.
Sharp asymptotics for arm probabilities in critical planar percolation.
\emph{Comm. Math. Phys.} \textbf{405} (2024), 182. \doi{10.1007/s00220-024-05028-0}. Cited from \arxiv{2205.15901}.

\bibitem{DKKMO}
H.~Duminil-Copin, K.~K.~Kozlowski, D.~Krachun, I.~Manolescu and M.~Oulamara.
Rotational invariance in critical planar lattice models.
Preprint, 2020. \arxiv{2012.11672}v2.

\bibitem{DMT}
H.~Duminil-Copin, I.~Manolescu and V.~Tassion.
Planar random-cluster model: fractal properties of the critical phase.
\emph{Probab. Theory Related Fields} \textbf{181} (2021), 401--449. \doi{10.1007/s00440-021-01060-6}. Cited from \arxiv{2007.14707}v2.

\bibitem{Fujimoto}
M.~Fujimoto.
Six-vertex model with rotated boundary conditions.
\emph{J. Stat. Phys.} \textbf{82} (1996), 1519--1539. \doi{10.1007/BF02183394}.

\bibitem{GPS}
C.~Garban, G.~Pete and O.~Schramm.
Pivotal, cluster, and interface measures for critical planar percolation.
\emph{J. Amer. Math. Soc.} \textbf{26} (2013), 939--1024. \doi{10.1090/S0894-0347-2013-00772-9}.

\bibitem{GP}
V.~Gorin and G.~Panova.
Asymptotics of symmetric polynomials with applications to statistical mechanics and representation theory.
\emph{Ann. Probab.} \textbf{43} (2015), 3052--3132. \doi{10.1214/14-AOP955}. Cited from \arxiv{1301.0634}.

\bibitem{HLP}
G.~H.~Hardy, J.~E.~Littlewood and G.~P\'olya.
\emph{Inequalities}, 2nd edition.
Cambridge University Press, 1952.

\bibitem{IP}
Y.~Ikhlef and A.~K.~Ponsaing.
Finite-size left-passage probability in percolation.
\emph{J. Stat. Phys.} \textbf{149} (2012), 10--36. \doi{10.1007/s10955-012-0573-z}. Cited from \arxiv{1202.5476v1}.

\bibitem{Jardine}
J.~Jardine.
Independent audit of OpenAI's math release (openai/math): final report, version~3.
Zenodo, October 28, 2026. \doi{10.5281/zenodo.23748731}.

\bibitem{Kesten80}
H.~Kesten.
The critical probability of bond percolation on the square lattice equals \(\frac12\).
\emph{Comm. Math. Phys.} \textbf{74} (1980), 41--59. \doi{10.1007/BF01197577}.

\bibitem{Kesten86}
H.~Kesten.
The incipient infinite cluster in two-dimensional percolation.
\emph{Probab. Theory Related Fields} \textbf{73} (1986), 369--394. \doi{10.1007/BF00776239}.

\bibitem{MNW}
D.~Mendelson, A.~Nachmias and S.~S.~Watson.
Rate of convergence for Cardy's formula.
\emph{Comm. Math. Phys.} \textbf{329} (2014), 29--56. \doi{10.1007/s00220-014-2043-8}.

\bibitem{OAI}
OpenAI.
Square-lattice FK interfaces and nested loops for \(1\le q<4\).
Preprint, OpenAI Math Release, September 23, 2026. \href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/Square-lattice-FK-interfaces-and-nested-loops-for-1-leq-q-lt-4-September-23-2026/paper.pdf}{PDF at commit \texttt{4eaee87}}.

\bibitem{PC}
OpenRSI Foundation.
Physics Commons, problem PC-9121: Sharp half-plane one-arm asymptotic for critical bond percolation on the square lattice.
\url{https://openrsi.foundation/openrsi-physics/#commons/p/PC-009121}. Read on December 24, 2026.

\bibitem{PeiN}
Y.~R.~Pei.
Near-critical percolation and the minimal spanning tree on the square lattice.
Version~2. Zenodo, 2026. \doi{10.5281/zenodo.25566933}.

\bibitem{Saving}
Y.~R.~Pei.
The power saving for mixed second differences in ``Square-lattice FK interfaces and nested loops for \(1\le q<4\)''.
Version~1. Zenodo, 2026. \doi{10.5281/zenodo.25583534}.

\bibitem{Pom}
Ch.~Pommerenke.
\emph{Boundary Behaviour of Conformal Maps}.
Springer, Berlin, 1992. \doi{10.1007/978-3-662-02770-7}.

\bibitem{Pov}
A.~M.~Povolotsky.
Exact densities of loops in O(1) dense loop model and of clusters in critical percolation on a cylinder: II. Rotated lattice.
\emph{J. Stat. Mech. Theory Exp.} (2023), 033103. \doi{10.1088/1742-5468/acbc21}.

\bibitem{Russo}
L.~Russo.
A note on percolation.
\emph{Z. Wahrsch. Verw. Gebiete} \textbf{43} (1978), 39--48. \doi{10.1007/BF00535274}.

\bibitem{SW}
P.~D.~Seymour and D.~J.~A.~Welsh.
Percolation probabilities on the square lattice.
\emph{Ann. Discrete Math.} \textbf{3} (1978), 227--245. \doi{10.1016/S0167-5060(08)70509-0}.

\bibitem{Smirnov}
S.~Smirnov.
Critical percolation in the plane: conformal invariance, Cardy's formula, scaling limits.
\emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{333} (2001), 239--244. \doi{10.1016/S0764-4442(01)01991-7}.

\bibitem{SmW}
S.~Smirnov and W.~Werner.
Critical exponents for two-dimensional percolation.
\emph{Math. Res. Lett.} \textbf{8} (2001), 729--744. \doi{10.4310/MRL.2001.v8.n6.a4}.

\bibitem{TYZ}
J.~Tsai, S.~C.~P.~Yam and W.~Zhou.
Conformal invariance of the exploration path in 2-d critical bond percolation in the square lattice.
Preprint, 2013. \arxiv{1112.2017}v5.

\bibitem{Zhou}
W.~Zhou.
An exact strip observable and the half-plane one-arm probability for critical bond percolation on the square lattice.
Preprint, 2026. \arxiv{2609.18421v1}.

\bibitem{ZhouSLE}
W.~Zhou.
SLE\(_6\) and 2-d critical bond percolation on the square lattice.
Preprint, 2026. \arxiv{2409.03235}v7.
\end{thebibliography}
\end{document}